\documentclass[reqno,12pt]{amsart}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[expansion=false]{microtype}
\usepackage[hidelinks]{hyperref}
\numberwithin{equation}{section}
\hypersetup{pdftitle={Cancellation at a common starting value in a Collatz descent bound},
    pdfsubject={Contributor: Sławomir Borzdyński}}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}

\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}

\newcommand{\E}{\mathbb E}
\newcommand{\Prob}{\mathbb P}
\newcommand{\Z}{\mathbb Z}
\newcommand{\one}{\mathbf 1}
\newcommand{\av}[1]{\langle #1\rangle}
\newcommand{\pos}[1]{[#1]_+}
\newcommand{\cost}{\mathcal P}
\newcommand{\calV}{\mathcal V}
\newcommand{\calH}{\mathcal H}
\newcommand{\osc}{\operatorname{v}}
\newcommand{\KL}{\operatorname{D}}
\newcommand{\raw}{\mathcal R}
\newcommand{\paid}{\mathcal B}
\newcommand{\ts}{\mathcal T}
\newcommand{\lgf}[1]{\lfloor\log_2 3^{#1}\rfloor}

\begin{document}
\title[Cancellation in a Collatz descent bound]{Cancellation at a common starting value\\ in a Collatz descent bound}
\author[Contributor: S. Borzdyński]{\NoCaseChange{Contributor: Sławomir Borzdyński}}
\date{January 2, 2027, version 2}
\thanks{\textbf{AI disclosure.} OpenAI ChatGPT and Codex contributed to the mathematical arguments, drafting, programming and verification under the contributor's direction.
The work has not been independently refereed.}

\begin{abstract}
    We give a finite comparison for the signed sums in Shaik's fixed-threshold Collatz argument.
    Several inverse depths charge the same integer.
    We cancel part of the contributions before averaging over residue classes and bound the loss at the ends of the resulting intervals of times.
    An integer calculation certifies a saving of $1\,140\,506\,447$ units of $10^{-12}$ in the original normalization.
    With the stated transport and certificate inputs from Shaik's preprint, this alone raises the lower bound for descent below $2^{71}$ from $9.12973\%$ to $9.92263\%$.
    We then compare the terminal averages at a common height and change the order in which pairs of binary words are counted in a second moment.
    A count of ones can contribute to several overlapping intervals of counts, each short enough for the same Fourier estimate.
    Splitting the contribution in this way allows us to increase the averaging widths and gives a conditional lower bound of $10.0354639729\%$.
    With additional stopping information the bound exceeds $10.1013026975\%$.
    A further use of a pointwise Fourier estimate raises it to $10.1031346907\%$.
    We specify the external inputs and the scope of the accompanying partial Lean proofs.
\end{abstract}
\maketitle

\section{The comparison and its consequences}\label{intro}

Write $Tz=z/2$ for even $z$ and $Tz=(3z+1)/2$ for odd $z$.
We consider the natural density
$$
    p(V)=\lim_{N\to\infty}\frac1N
    \#\{1\le z\le N:T^h z<V\text{ for some }h\ge0\},
    \qquad V=2^{71}.
$$
The threshold is fixed, the inequality is strict and time zero is allowed.
Shaik records $p(V)>0.0912973$ in \cite[Theorem 1(a)]{S}.
Existence of this density also follows from the Lean proof in \cite[Stage C]{Lean}.
We use the first version of \cite{S} throughout.
Labels such as F8 and H27 refer to equations in that version.

The order of the quantifiers matters here.
Tao \cite[Theorem 1.3]{Tao} proved that for every function $F_0(n)$ tending to infinity the minimum of the orbit of $n$ falls below $F_0(n)$ outside a set of logarithmic density zero.
Natural-density versions are given by Allikvere \cite{Allikvere}, Mazur \cite[Theorem 1.1]{Mazur} and \texttt{fourier\_wren} \cite[Theorem 1]{Renewal}.
For an estimate at a prescribed height, the dependence of the exceptional proportion on that height is crucial.
For instance, an upper bound $C(\log V)^{-\alpha}$ with unspecified $C$ and $\alpha>0$ yields no numerical estimate at $V=2^{71}$.

There is also a direct way to count starts reaching $1$.
Krasikov and Lagarias \cite{KL} used difference inequalities to obtain at least $X^{0.84}$ such starts below $X$ for all sufficiently large $X$.
Lau \cite[Corollary 1.2]{Lau} gives an explicit positive proportion with a time bound for the ordinary Collatz map, in which an odd step sends $n$ to $3n+1$.
Shaik \cite[Theorem I.1]{Rate} gives a positive lower density bound uniform in the choice of a fixed $c>3/\log(4/3)$ for arrival within $c\log X$ ordinary steps.
In this paper we impose no time bound.
Passing to the shortened map $T$ preserves the orbit minimum since the omitted value $3n+1$ exceeds $n$.

To see why one might improve the estimate, consider an integer whose first few iterates all stay above it in the homogeneous model.
It can occur in many terms of F8.
A positive row and a negative row see the very same indicator of permanent avoidance of the threshold.
Bounding them separately loses this restriction.
Our first result measures a part of that loss.
The main difficulty is that the rows generally stop at different times.

We first describe the two quantities being compared.
Put $\delta=2^{-14}$ and, for $x\ge0$, let
\begin{equation}\label{weights}
    \begin{split}
        H(x)&=\sum_{j\ge1}\left(\frac1j-\frac1{j+x}\right),\qquad
        F(x)=\begin{cases}xH(x)&x\le1,\\1&x>1,\end{cases}\\
        \chi(x)&=\pos{F(x)-F(\delta)},\qquad g(x)=\chi(x)-\chi(x/2).
    \end{split}
\end{equation}
Here $\pos{x}=\max(x,0)$.
Let $a_1,a_2,\ldots$ be independent with $\Prob(a_j=l)=2^{-l}$ for $l\ge1$.
Write
$$
    S_j=a_1+\cdots+a_j,\qquad
    \beta_i=\sum_{j=1}^i3^{j-1}2^{-S_j}.
$$
Reduce dyadic fractions modulo odd integers by inversion.
On $\Z/3^i\Z$ let $W_i(u)=3^i\Prob(\beta_i=u\bmod 3^i)$ and put
$$
    R_i(u)=3^i\Prob\big(\beta_i=u\bmod 3^i,\
             3^j<2^{S_j}\text{ for }1\le j\le i\big).
$$
Thus $W_0=R_0=1$, and $R_i=0$ for $i<0$.
We use periodic lifts without changing the symbols.
Both densities vanish on multiples of three for $i>0$.
The signed weight in the first range of F8 divided by $1000$ is
\begin{equation}\label{xi}
    \xi_i=R_i-\frac1{1000}\sum_{l=1}^5 c_lR_{i-8l},
    \qquad (c_1,\ldots,c_5)=(607,304,59,23,7).
\end{equation}
This follows by differencing the weights $(1000,393,89,30,7)$.

Let $r_h(z)$ count odd inputs among the first $h$ steps from $z$.
A time $h$ is admissible if $3^{r_j(z)}>2^j$ for $1\le j\le h$.
Time zero is admissible.
For now take \emph{any} function $f$ on the nonnegative integers with $0\le f\le1$ and $f(z)=0$ for $z<V$.
Define
\begin{equation}\label{Ti}
    \begin{split}
        \ts_{i,b}(z)&=\sum_{\substack{h\ \mathrm{admissible}\\r_h(z)+b<113}}
                    g\big(z/(3^i2^h)\big),\qquad
        \ts_i=\ts_{i,i},\\
        \raw&=\sum_{z\ge1}\frac{f(z)}{z\log 2}\sum_{i=0}^{112}\xi_i(z)\ts_i(z).
    \end{split}
\end{equation}
Admissibility implies $h<178$ in these sums and $g$ vanishes from $2$ onwards.
All sums in \eqref{Ti} are therefore finite.

An admissible parity word $\epsilon$ of length $h$ with $r$ ones is used in row $i$ if $44\le i+r<113$.
For $L=3^i2^h$ and $u\bmod 3^i$, let $\theta L$ be the representative in $[0,L)$ of this word and residue.
Indeed a word determines one binary residue by successive lifting, and the two moduli are coprime.
Write
$$
    Q_{i,\epsilon}(u)=\sum_{a=0,1}
        \frac{g(a+\theta)}{(a+\theta)\log 2}\,f((a+\theta)L),
$$
with zero contribution at the origin.
With brackets denoting the uniform mean over all $3^i$ residues, we have
\begin{equation}\label{raw}
    \raw=\sum_{i,h,\epsilon}2^{-h}\av{\xi_i Q_{i,\epsilon}} .
\end{equation}
In fact $2^{-h}3^{-i}=1/L$ and a given $z$ selects exactly one word.
Adding smaller values of $i+r$ in \eqref{Ti} has no effect, since $2L\le2\cdot3^{44}<V$ there.

Here is the upper sum $\paid$.
Omit $2L\le V$ and put $\lambda_{ih}=1$ except when $L<V<2L$.
In this case put $x=V/L-1$ and use the G1 multiplier
\begin{equation}\label{cap}
    \lambda_{ih}=2^{-20}\left\lceil2^{20}
       \left(1-\frac1{0.693148}
          \sum_{\substack{1\le j\le199\\ j\ {\rm odd}}}\frac{x}{j(j+x)}
       \right)\right\rceil .
\end{equation}
For $i=1,\ldots,7$ set
$$
    (J_1,\ldots,J_7)=(44,46,47,49,49,49,49).
$$
In \eqref{raw} replace $\xi_i$ by $\pos{\xi_i}$ for $i\le40$.
In row zero replace every $Q$ by $\lambda_{0h}$.
In rows $1\le i\le7$ replace $Q$ by $\lambda_{ih}$ whenever $r\ge J_i$.
Leave all other tests unchanged.
The resulting sum is $\paid$.
We use the constants
$$
    \begin{gathered}
        \cost=\frac{693148\cdot10^9}{8\cdot1519},\qquad
        \kappa=\frac12\log(4/3),\qquad c_*=1-F(\delta),\\
        D=10^{12}(1-2^{-27})\sum_{j=0}^6\frac{1}{(2j+1)7^{2j+1}}.
    \end{gathered}
$$

\begin{theorem}[Finite comparison]\label{finite}
    For every $f$ as above,
    $$
        \cost(\paid-\raw)\ge 1\,140\,506\,447.
    $$
    Using a single order of allocation and only rows up to $17$ for cancellation on the units gives $1\,080\,990\,911$ in place of $1\,140\,506\,447$.
\end{theorem}

Only the second statement restricts the allocation on the units.
Both statements use the same sum $\paid$.
The proof occupies Sections~\ref{sites}--\ref{compute}.
It uses exhaustive finite calculations with directed rounding.
The result makes no assumption on correlations of the digits or on the spectral certificate of \cite{S}.

For the application we take $f(z)=\one_{\{T^n z\ge V\ \forall n\ge0\}}$ and write $\bar f=1-p(V)$.
We state our dependencies explicitly, since the finite comparison can be checked separately.

\begin{definition}[External inputs]\label{inputs}
    We use the following parts of \cite{S} and its source release \cite{data}, at the specified value of $V$.
    \begin{enumerate}
        \item[(I)] We assume the transport identities and estimates of \cite[\S6.10 and Appendix F]{S}, including the last-exit removal F6--F8, the signed change formula in F.4, and convergence in P13 and F.5 with fixed integral height multiplier.
        We retain the bounds for the unchanged advances and changes in Table~\ref{ledger}, with the separate rounding conventions of F.3 and F.4.
        The initial crossing vanishes and the limiting one is $c_*\kappa\bar f$.
        \item[(II)] We assume the class, mean and uniform row estimates of Appendices G and H for the original masses, including the first-range total $103\,326\,247\,450$ in the normalization $\cost$ and the estimates for changes in H.3.
        Uniformity is over tests satisfying the stated restrictions, with one common test across the columns of a row.
        Section~\ref{transfer} specifies the application to $\paid$.
        \item[(III)] We assume the operator bounds underlying the stored rows of H.6.5, the moment bounds H29--H31 with their initial data, H26 and the infinite remainder bound for the list starting at $680$.
        We use H26 uniformly in the ternary unit and the interval of indices.
        Sections~\ref{bridge}--\ref{reprice} specify the original comparison, and Section~\ref{windows} changes the widths on a finite interval using the same moment and Fourier inputs.
        Section~\ref{packing} recalls the weights and the meaning of the two moment inputs of H.6.4.
        \item[(IV)] For the improved estimates on levels $5800$ to $13000$ we use the stopping property \eqref{stop} from the calculation for H27, including its reported range of stopping depths.
    \end{enumerate}
    We specify separately when we use the pointwise estimate H28, given in \eqref{pointwise}, to improve the costs above $13000$.
    The original costs in (III) retain their own dependencies throughout.
\end{definition}

\begin{theorem}[Conditional density bounds]\label{conditional}
    Under inputs (I)--(III),
    $$
        p(2^{71})>0.100354639729 .
    $$
    With (IV) we obtain
    $$
        p(2^{71})>0.101013026975 .
    $$
    Adding the pointwise estimate H28 for the new rows above $13000$ gives $p(2^{71})>0.100372959661$ without (IV).
    With both additional inputs we obtain
    $$
        p(2^{71})>0.101031346907 .
    $$
\end{theorem}

For orientation, changing just the first sum in the original calculation \cite[\S6.10]{S}, with its original subsequent estimates, gives
$$
    \bar f D\le130\,708\,726\,010-1\,140\,506\,447=129\,568\,219\,563.
$$
This already gives $p(V)>0.099226313102$.
The further gains in Theorem~\ref{conditional} come from the comparison with the limiting density.
We bring five terminal averages to one common height and, when (IV) is available, use an entropy estimate for the Syracuse law.
We count pairs of words in each residue class in an order chosen from its first eight ternary digits.
This choice in Section~\ref{packing} is independent of the order in which we allocate masses in Theorem~\ref{finite}.

The last improvement concerns how we combine words with different numbers of ones.
The Fourier estimate H26 controls a group of up to $256$ consecutive counts when the corresponding Fourier indices are large enough.
A fixed partition can put two large contributions on opposite sides of a boundary, so they enter two separate square roots.
In Section~\ref{windows} we split each contribution among several short intervals before applying the estimate.
We then change the averaging widths on levels $2000$ to $5797$ and recompute the cost of every change of width there.
With both additional inputs this raises the bound of the first version from $10.0869162952\%$ to $10.1031346907\%$.

For the application to convergence, Barina \cite[\S6]{Barina} reports a computational verification for all positive starts below $2^{71}$.
Under this additional hypothesis any start counted by $p(V)$ reaches $1$, and the converse holds since $1<V$.
Thus the same bounds apply to $p(2)$, as in the corollary to \cite[Theorem 1]{S}.
Neither theorem above uses this finite verification.

\section{Cancellation before averaging}\label{sites}

\subsection{The cost of filling a pair}
Write $w(x)=(F(x)-F(x/2))/x$ with $w(0)=0$.
We use two elementary identities from \cite[F.1]{S}.
For $0\le x\le1$,
\begin{equation}\label{pair}
    w(x)=\sum_{j\ge1,\ j\ {\rm odd}}\frac{x}{j(j+x)},
    \qquad w(x)+w(1+x)=\log 2 .
\end{equation}
The first identity follows by removing the even terms from $H(x)$.
For the second, separating even and odd denominators up to $2m$ and taking the limit gives
$$
    H(x/2)+H((1+x)/2)=2\big(H(x)-\log 2+(1+x)^{-1}\big).
$$
Here the difference of the harmonic sums of lengths $2m$ and $m$ tends to $\log 2$.
Substitution proves \eqref{pair}, also at zero.
In particular $p_*(x)=w(x)/\log 2$ increases on $[0,1]$.
Clipping decreases each nonnegative difference.
Thus the two site weights before clipping and multiplication by $f$ are $p_*(\theta)$ and $1-p_*(\theta)$.
If $L<V<2L$, only the upper site can contribute and it requires $\theta\ge V/L-1$.
This proves $0\le Q\le\lambda_{ih}\le1$ by \eqref{cap}.

For $2L>V$ the summands in $\paid-\raw$ are therefore nonnegative after grouping the two sites.
On a filled row with $\lambda_{ih}=1$ we may also split the full price between the two sites in the proportions just given.
The unnormalized full weight at $z$ is
$$
    g_0(z/L)=F(z/L)-F(z/(2L)).
$$
In a site sum it carries the factor $1/(z\log 2)$.
This split will be used only where $\lambda_{ih}=1$.

\subsection{A comparison of times}
Fix $z\ge V$.
Write $m_b$ for the number of admissible times with $r_h<113-b$.
These times form the initial interval $[0,m_b)$ of integers.
For $i\le40$ put $a_i(h)=\chi(z/(3^i2^h))$.
All the $a_i$ decrease weakly and have the same initial value.
For $2^s3^i\le3^b$ and $b\le40$,
\begin{equation}\label{shift}
    \sum_{0\le h<n+s}g(z/(3^i2^h))
    =a_i(0)-a_i(n+s)\le a_b(0)-a_b(n).
\end{equation}
The sum on the left need not be restricted to admissible times.

Set $t=\ts_{7,17}$.
For $8\le b\le17$ we have $t\le\ts_b$ by \eqref{shift} and $m_{17}\le m_b$.
For $b=18,19,20$ take $s_b=\lgf{b-7}$, respectively $17,19,20$.
Then
\begin{equation}\label{debit}
    t\le\ts_b+e_b,\qquad
    e_b=\sum_{m_b+s_b\le h<m_{17}}g(z/(3^7 2^h)).
\end{equation}
Put $e_b=0$ for the earlier rows.
In this tail the earlier time $h-s_b$ is still admissible, but has already reached the cutoff for row $b$.
Consequently
\begin{equation}\label{tailcount}
    113-b\le r_{h-s_b}\le r_h\le95,\qquad
    r_h-r_{h-s_b}\le b-18,\qquad h\le150 .
\end{equation}
The last bound follows from $2^h<3^{95}<2^{151}$.
For example, all the last seventeen inputs must be even when $b=18$.

\subsection{The units}
Suppose $3\nmid z$.
Use nonnegative amounts $d_b(z)$ for $8\le b\le20$ and $C_i(z)$ for $1\le i\le7$ subject to
\begin{equation}\label{pool}
    d_b\le\pos{-\xi_b},\qquad C_i\le R_i,\qquad
    \sum_{i=1}^7 C_i\le\sum_{b=8}^{20} d_b.
\end{equation}
We will construct them on finite residue classes.
They are extended by zero to multiples of three.

In row $i$ let $h_i=\lceil\log_2(V/3^i)\rceil$ and select the admissible times with
\begin{equation}\label{main}
    h\ge h_i,\qquad J_i\le r_h\le95 .
\end{equation}
We allow any of these times to be omitted.
Let $u_i$ and $x_i$ be the sums of $g(z/(3^i2^h))$ and $g_0(z/(3^i2^h))$, respectively, at the selected times.
In row zero select two disjoint families of admissible times $h\ge72$,
$$
    A=\{r_{h-6}<49\},\qquad B=\{r_{h-11}<49\le r_{h-6}\}.
$$
Write $a,b'$ for the sums of $g(z/2^h)$ on $A,B$.
Put $y_i=0$ for $i\le3$, $y_4=y_5=y_6=a$ and $y_7=a+b'$.

\begin{lemma}\label{reuse}
    We have $u_i\le x_i$ and $u_i+y_i\le t$.
    In row zero we can allocate up to $\min(1,C_4+C_5+C_6+C_7)$ on $A$ and $\min(1,C_7)$ on $B$.
\end{lemma}
\begin{proof}
    The first inequality is immediate from clipping.
    For $i\le3$ use $\ts_{i,17}\le t$.
    For $i\ge4$ let $n=m_{64}$, so the selected times in \eqref{main} lie in $[n,m_{17})$.
    A time in $A$ satisfies $h<n+6$, and one in $A\cup B$ satisfies $h<n+11$.
    Apply \eqref{shift} from row zero to row $i$ with $s=6$ for $4\le i\le6$ and $s=11$ for $i=7$.
    Adding the selected terms from $[n,m_{17})$ proves $u_i+y_i\le\ts_{i,17}\le t$.
    The proposed fractions of $a,b'$ have sum at most $\sum_i C_i y_i$.
\end{proof}

The following inequality explains the use of a common starting value.
It applies before any average over ternary classes.
\begin{proposition}\label{allocation}
    With \eqref{pool} we have
    \begin{equation}\label{cancel}
        \begin{split}
            &\sum_{i=1}^7(R_i u_i+C_i y_i)+\sum_{b=8}^{20}\xi_b\ts_b\\
            &\hspace{4mm}\le\sum_{i=1}^7(R_i-C_i)x_i+
                    \sum_{b=8}^{20}\pos{\xi_b}\ts_b+
                    \sum_{b=18}^{20} d_b e_b .
        \end{split}
    \end{equation}
\end{proposition}
\begin{proof}
    The $i$th summand is at most $(R_i-C_i)x_i+C_i t$ by Lemma~\ref{reuse}.
    Also $\xi_b\ts_b+d_b t\le\pos{\xi_b}\ts_b+d_b e_b$ by \eqref{debit}.
    Sum and use $t\ge0$.
\end{proof}

To pass to the actual sum, choose fractions $B_A,B_B$ between zero and the respective bounds of Lemma~\ref{reuse}.
Let $x_A,x_B$ be the sums corresponding to $a,b'$ with $g_0$ in place of $g$.
Multiply \eqref{cancel} by $f(z)$ and use
$$
    a+b'\le\sum_i C_i y_i+(1-B_A)x_A+(1-B_B)x_B .
$$
For the nonnegative coefficients $R_i-C_i$ and the tail, use $f\le1$.
The positive parts in rows $8$ to $20$ retain the original factor $f$.
Subtracting from the full prices of the selected sites, and the positive parts in the other rows, gives a saving at least
\begin{equation}\label{sitecredit}
    \frac{1}{z\log 2}\left(
       \sum_{i=1}^7 C_i x_i+B_Ax_A+B_Bx_B-\sum_{b=18}^{20} d_b e_b
    \right).
\end{equation}
For $0<z<V$ use the same formula with $e_b=0$, since the original terms vanish.
Thus the weights in the saving are the \emph{full} weights, even when $f$ is zero.
All selected sites satisfy $44\le i+r_h<113$ and have multiplier one.
Indeed $r_h\le59$ on $A\cup B$ and admissibility at $h\ge72$ gives $r_h\ge46$.
Terms at smaller $i+r_h$ in the telescopes vanish after multiplication by $f$.
We may discard any further nonnegative difference on unselected pairs.

\subsection{Multiples of three}
If $3\mid z$, only rows zero and $8l$ for $1\le l\le5$ can be nonzero.
For $z\ge V$, \eqref{shift} gives $\ts_{0,8l}\le\ts_{8l}$.
Hence at an admissible time in row zero we can save the fraction
$$
    c(r_h)/1000,\qquad c(r)=\sum_{1\le l\le5,\ r+8l<113}c_l
$$
of the full site weight, by filling the remaining nonnegative fraction.
At $h=71$ the lower site lies below $V$ for every word, so $f$ vanishes there, and $c(r_{71})=1000$.
There we count the lower site once regardless of residue and count the upper site only on multiples of three.
Earlier times in row zero have no mass.
This convention separates the contribution from both families in Lemma~\ref{reuse}.

\section{A finite certificate for the saving}\label{compute}

We give details of the finite calculation, including how to verify the choice of coefficients without repeating a search for them.
All the quantities below are rounded in the direction required for a lower bound on the saving.
The files beginning with \texttt{e018} in the supplement implement this section.

\subsection{Inverse bounds and allocation}
For two arrays on successive ternary levels use the operator
$$
    \mathcal A(P,Q)(x)=\tfrac12P(2x)
        +\tfrac32\one_{x\equiv2\bmod3}Q((2x-1)/3),
$$
with the second argument evaluated only on the indicated class.
Expanding the first gap in the law of $\beta_b$ gives $W_b=\mathcal A(W_b,W_{b-1})$.
Indeed each initial zero in a fair bit stream doubles the argument, and at the first one the modulus loses one ternary digit.
The factor $3$ converts probability to density.
In particular $\max W_b\le3\max W_{b-1}$.

Start with level zero exact.
For a lower array start the iteration at zero, and for an upper array at three times the maximum upper value on the preceding level.
Use $36$ iterations with the corresponding bound for the second argument.
Round after each operation $\mathcal A$ downwards or upwards on the grid $2^{-20}$.
At positive depth multiples of three may be set to zero.
Monotonicity proves both bounds for every iteration count.

To obtain $R_b$, expose $l_b=\lgf{b}$ bits.
For a prefix of length $t$ with $j$ ones impose $3^j<2^t$ at every positive time.
This is equivalent to the conditions defining $R_b$, since the hardest test for each count occurs when that count is first reached.
After $l_b$ the tests are automatic.
At $t=l_b$ initialize the entries for $j=0,\ldots,b-1$ with $W_{b-j}$.
At each preceding time apply $\mathcal A$ to the entries at $j,j+1$, using zero for an inadmissible branch.
At $t=0$ read the entry for $j=0$.
This procedure preserves the bounds.

Keep at most $17$ ternary digits.
Beyond depth $17$ we need only upper bounds.
The even argument is still known to this precision.
For the odd branch take the maximum of the three upper values extending the known $16$ digits of its argument.
Before level $18$ round the upper arrays up to the coarser grid $2^{-16}$ and continue on it.
Writing bars and underlines for these bounds and $G_0=2^{20}$, set on units
$$
    d_b=\pos{
        G_0^{-1}\left\lfloor G_0(0.607\underline R_{b-8}
                       +0.304\underline R_{b-16})\right\rfloor
          -\overline R_b},\qquad 8\le b\le20.
$$
This gives the first inequality of \eqref{pool}.
The sum of the numerators $G_0\sum_b d_b$ over all units modulo $3^{17}$ is $81\,267\,012\,639\,620$ through row $17$ and $89\,721\,798\,855\,162$ through row $20$.

On each of the $1458$ unit classes modulo $3^7$ use the order specified by one digit of \texttt{e018\_policy.txt}.
The classes are in increasing order of their least nonnegative representatives.
The digits index the tuple \texttt{ORDERS} in \texttt{e018\_savings.py} in hexadecimal starting at zero.
For an order of $1,\ldots,7$, initialize $q=\sum_b d_b$ and successively put
$$
    C_i(x)=\min\left(\underline R_i(x),
              \min_{y\equiv x\bmod 3^{i+10}}q(y)\right),
         \qquad q\gets q-C_i .
$$
Each subtraction leaves $q\ge0$, proving \eqref{pool}.
Each level $i+10$ refines the class of choice.
For families $A,B$ take the minima on each class modulo $3^{11}$ of the respective fractions in Lemma~\ref{reuse}.
For $A$ the sum inside the minimum is formed on a common lift.
The simpler certificate stops at row $17$ and uses the order $7,4,1,2,3,5,6$ everywhere.

\subsection{Uniform lower bounds on a class}
For each of our nine allocations form its successive minima on classes modulo $3^{i+d}$, where $0\le d\le10$ for $i>0$.
For each family at $i=0$ use $1\le d\le11$.
The initial previous value is zero.
The differences from the lifted previous minima are nonnegative.
We use zero in place of the minimum at $i=1,d=3$ in both certificates, retaining the actual value at $d=4$.
This simply postpones a part of the expansion.
If $n_b$ is the sum of the integer numerators of the minima at level $b=i+d$, the mean of the corresponding increment is
\begin{equation}\label{amount}
    A_{i,d}=\frac{n_b-3n_{b-1}}{G_0 3^b}.
\end{equation}
The mean includes the zero values on nonunits.
A family index is understood when $i=0$.

Let $P(h,r)$ count admissible words of length $h$ with $r$ ones.
Start at $P(0,0)=1$ with all other initial entries zero.
At positive time add the two Pascal predecessors and discard entries with $3^r\le2^h$.
At $d=0$ the two-site identity gives the exact normalized price
$$
    L_{i,0}=\sum_{h=h_i}^{150}2^{-h}\sum_{r=J_i}^{95}P(h,r).
$$
Here and below price means a lower bound for the weight removed per unit of the mean increment.

Take $d>0$, $q=3^d$, $M=2^v$.
Use $v=\min(15+d,24)$ in positive rows and $v=\min(15+d,23)$ in row zero, where only $d\ge3$ is needed.
Fix an admissible prefix of length $t'=h-v$ with $j$ ones, and one residue modulo $3^{i+d}$.
The possible starts and their images have the form
\begin{equation}\label{progression}
    \begin{split}
        z&=z_0+2^{t'}3^{i+d}l,\qquad
        z/(3^i 2^h)=q(l+\eta)/M,\qquad 0\le\eta<1,\\
        T^{t'}z&=Y+3^{j+i+d}l ,
    \end{split}
\end{equation}
where $z_0$ is the least nonnegative representative.
The unknown $Y$ induces a cyclic translation of $l$ modulo $M$.
This uses only the invertibility of the step.

Starting from $3^{j+i+d}l\bmod M$, let $n_s$ count the odd inputs during the first $s$ suffix steps.
Define a periodic flag by the tests
$$
    \max_{0\le s\le v}2^s/3^{n_s}<3^j/2^{t'},
    \qquad J_i\le j+n_v\le95 .
$$
For $i=0$ replace the second test by membership in $A$ or $B$, using $j+n_{v-6}$ and $j+n_{v-11}$.
Our computation checks for every $h$ that summing the flag counts against $P(t',j)$ gives the admissible word count with the prescribed restrictions.
For $A$ count extensions from time $h-6$ with fewer than $49$ ones.
For $A\cup B$ use $h-11$ instead.
The last possible times are $82$ and $87$, respectively, since $\lgf{48}=76$.

\begin{lemma}\label{levels}
    Let $S_0=2^{22}$.
    Approximate the full normalized weight on $[0,2)$ from below by a step function on intervals of length $1/64$, with integer heights in units of $1/S_0$.
    Suppose its positive superlevel sets are intervals.
    For a level of width $a/64$ set
    $$
        l_0=\left\lfloor\frac{aM}{64q}\right\rfloor,\qquad
        m=\max\{0,\lfloor(l_0+1)/G\rfloor-1\},
    $$
    where $G$ is a power of two dividing $M$.
    Let $U_{i,d}(h,j)$ be the sum, over successive positive heights, of the height increment times the least flag count in any $m$ consecutive aligned blocks of $G$ indices in the cyclic list.
    Then a valid price is
    \begin{equation}\label{window}
        L_{i,d}=q\sum_h 2^{-h}\sum_j P(h-v,j)\,U_{i,d}(h,j)/S_0 .
    \end{equation}
    The sum starts at $h_i$ for $i>0$ and at $72$ for $i=0$.
\end{lemma}
\begin{proof}
    By \eqref{progression} the interval contains at least $l_0$ consecutive indices, including for half-open intervals.
    Translate these indices by the unknown phase of the flag.
    At most $G-1$ initial indices are lost before reaching a block boundary.
    The remaining interval contains at least $m$ complete blocks.
    Taking a different worst interval at every height can only lower the sum.
    The site multiplier is $1/(3^i2^h)$ after normalizing the weight.
    Summing the increments on $3^{i+d}$ classes therefore accounts for the factor $q$.
\end{proof}

In the computation $G$ is the largest power of two with $96qG\le M$, or $1$ if none exists.
On the first half take $p_*$ at the left endpoint and on the second half $1-p_*$ at the right endpoint translated by $-1$.
Use the first $128$ odd denominators of \eqref{pair}, the bounds $0.693147<\log 2<0.693148$, and an upper remainder $x/510$ by integration of $x/j^2$ with spacing two.
Round down and truncate at zero.
Monotonicity on the two halves gives the interval property.
The largest period is $2^{24}$.
The $83$ nontrivial prices and the seven full prices agree with the corresponding integer entries of \texttt{E014Compensation.lean}.
The other nine entries are unused.
The verifier computes all prices before it reads that table.
In the table the stored integer for a price is $2^{202}L_{i,d}/3^d$.
Thus the factor $3^d$ in \eqref{window} cancels the corresponding part of the denominator in \eqref{amount}.
The sum of products can be evaluated with common denominator $3^7\,2^{222}$.
It checks $qU_{i,d}(h,j)\le S_0$ times the flag count for every pair.
This last check will also bound the possible overlap at the boundary.

\subsection{The cost of the three tails}
For a fixed word and class modulo $3^7$, the sum of the weights divided by $z\log 2$ is at most $1/(3^7 2^h)$ by \eqref{pair}.
Take $\max d_b$ before summing over the classes.
In \eqref{tailcount} keep admissibility up to $h-s_b$ and count the remaining bits only by their number of ones.
The resulting upper bound for the loss in units of $\cost$ is
$$
    \cost\sum_{b=18}^{20}(\max d_b)
    \sum_{v=0}^{150-s_b}2^{-v-s_b}
       \sum_{j=113-b}^{95}P(v,j)\sum_{l=0}^{95-j}\binom{s_b}{l}.
$$
The respective maxima in units of $1/G_0$ are $1\,362\,611$, $1\,294\,734$ and $813\,794$.
The displayed number lies between $2$ and $3$.
We round up once, to $3$.

\subsection{Two short calculations with ten final bits}\label{boundary}
We use $M=2^{10}$ and $Q_0=2^{24}$ here.
Let $L_a^-,L_a^+$ be lower integer bounds, in units of $1/Q_0$, for $p_*(a/M)$ and $1-p_*((a+1)/M)$ respectively.
Use the same series bounds as in Lemma~\ref{levels}.

For row zero fix a prefix of length $t'=h-10$ with $j$ ones.
The representatives are $z=b+2^{t'}(a+lM)$ with $0\le b<2^{t'}$, $0\le a<M$ and $l=0,1$.
The condition $3\mid z$ is $a+lM\equiv u\bmod3$ for a common unknown $u$.
Set $D_{h,j}(a)=c(j+n_{10})$ if the suffix starting at $3^ja\bmod M$ maintains admissibility, and zero otherwise.
For this prefix a lower bound before division by $1000 Q_0 2^h$ is
\begin{equation}\label{nonunit}
    \min_{u\bmod3,\ y\bmod M}\sum_{a=0}^{M-1}D_{h,j}(a+y)
       \left(L_a^-\one_{\{a\equiv u\bmod3\ \text{or }h=71\}}
       + L_a^+\one_{\{a+M\equiv u\bmod3\}}\right).
\end{equation}
The two offsets may be minimized independently.
Multiply by $P(t',j)$ and sum over $j$ and $71\le h\le164$ with the indicated divisor.
Indeed $c(r)>0$ requires $r\le104$.
Multiplication by $\cost$ and rounding down gives $423\,083\,630$.

For $i=1,2,3$ use only $h=h_i-1,h_i$ and $J_i\le r_h\le95$.
Write $y=V/L$ and $\lambda=\lambda_{ih}$.
Before multiplying by $R_i$, the gap $\lambda-Q_{i,\epsilon}(u)$ is at least
\begin{equation}\label{boundaryprice}
    \begin{cases}
        \lambda & y>1,\ \theta<y-1,\\
        \pos{\lambda-1+p_*(\theta)} & y>1,\ \theta\ge y-1,\\
        p_*(\theta)\one_{\{\theta<y\}} & y<1 .
    \end{cases}
\end{equation}
The first case loses both sites, the second loses the lower site and the third uses only its disappearance below threshold.

Set $q'=3^i$ and use $\theta=(l+\eta)/(q'M)$, $0\le l<q'M$, $0\le\eta<1$, for the lower sites of a fixed prefix.
The boundary $q'My=2^{71-t'}$ is integral.
Thus the strict tests are decided by $l$ alone.
Use $L^-_{\lfloor l/q'\rfloor}/Q_0$ for the lower bound on $p_*$.
Multiply \eqref{boundaryprice} by $R_i(u_0+2^{t'}l)$ rounded down to the grid $2^{-18}$.
At these depths one may solve for $W_i$ exactly by summing the doubling cycle of length $2\cdot3^{i-1}$ and dividing by $1-2^{-2\cdot3^{i-1}}$.
Then apply the restricted recursion.
Sum by $l\bmod M$ and minimize the scalar product with the admissibility flag over $u_0\bmod q'$ and cyclic translations at step $3^j$.
After multiplication by $P(t',j)$, summation over $j$ and division by $q'2^h$, denote the resulting lower bound by $E_{ih}$.
The verifier checks it against the six lower bounds used in the Lean data.

At $h=h_i-1$ there is no previous credit.
At $h=h_i$ put
$$
    H_{ih}=\av{C_i}\,2^{-h}\sum_{r=J_i}^{95}P(h,r).
$$
This bounds the part of \eqref{window} already credited on that date by the flag count check after Lemma~\ref{levels}.
It also works for the postponed increment.
Whenever the boundary price is better, remove that entire time from $u_i$ and use \eqref{boundaryprice} instead.
Lemma~\ref{reuse} still applies.
Thus the additional credit is at least $\sum_{i,h}\pos{E_{ih}-H_{ih}}$, with $H_{i,h_i-1}=0$.
We never add two credits for the same pair.

For clarity, the following are integer lower bounds for $1000\cost(E_{ih}-H_{ih})$.
They use the six numerators in \texttt{edgeData} at denominator $3^{13}2^{115}$ and the new values of $H_{ih}$.
$$
    \begin{array}{c|r|r|r}
        i& h_i & h_i-1\text{ contribution}& h_i\text{ contribution}\\ \hline
        1 &70 &12\,341\,516\,590 & 2\,616\,733\,563\\
        2 &68 &   953\,293\,870 & 3\,204\,019\,441\\
        3 &67 & 1\,104\,982\,687 &   299\,415\,958
    \end{array}
$$
Their sum is $20\,519\,962\,109$.

\begin{proof}[Conclusion of the proof of Theorem~\ref{finite}]
    Summing \eqref{amount} times \eqref{window} and the full prices, multiplying by $\cost$ and rounding down gives $696\,902\,858$.
    The boundary correction, rounded down separately, is $20\,519\,962$.
    Including \eqref{nonunit} and the tail gives
    $$
        423\,083\,630+696\,902\,858+20\,519\,962-3=1\,140\,506\,447 .
    $$
    The single-order calculation gives $657\,907\,281$ for the windows and full prices, with neither a tail nor a boundary correction.
    Adding \eqref{nonunit} proves the second assertion.
\end{proof}

\section{Using the original row estimates}\label{transfer}

We now specialize $f$ to the permanent avoidance indicator.
Let $B_1$ denote the principal contribution from advances $44$ to $112$ in F8, after the replacements of F9.
The factor in F8 and \eqref{raw} give
\begin{equation}\label{firstcost}
    10^{12}B_1=\frac{\log 2}{0.693148}\cost\,\raw.
\end{equation}

\begin{proposition}\label{upper}
    Under input (II), $\cost\,\paid\le103\,326\,247\,450$.
\end{proposition}
\begin{proof}
    For each word retain its mass $2^{-h}\lambda_{ih}$ and write $Y=Q/\lambda_{ih}$.
    The original restrictions are upper bounds for class averages and weighted means of these tests in $[0,1]$.
    In rows $8$ to $40$ use $Y\one_{\xi_i\ge0}$ with the same deletion in every column.
    This gives exactly $\pos{\xi_i}Y$ after multiplication by the original signed weight.
    It preserves all the restrictions, including those applied before summing over times in H.2.
    There are no changes from row $41$ on.

    For the variance bound it suffices to retain the original majorant given by the right side of G7.
    In fact for a probability measure $\Omega$, word masses $m_l\ge0$, means $\E_\Omega Y_l\le\mu_l$, $0\le M\le1$ and $p=\E_\Omega M$, we have
    $$
        \E_\Omega\left(M\sum_l m_lY_l\right)
           \le\sum_l m_l\min(p,\mu_l).
    $$
    Each summand is bounded in the two indicated ways.
    This argument applies to the new tests and hence gives the same majorant in G8.
    The variance itself need not decrease.

    It remains to justify increasing some tests to one.
    Row zero is charged in full, with $h\ge71$.
    Rows $1$ to $7$ have just the column $R_i$.
    The smallest modified indices $k=i+r$ in these rows are
    $$
        45,\ 48,\ 50,\ 53,\ 54,\ 55,\ 56.
    $$
    In the class estimates G.3 let $d'$ be the number of unfixed digits.
    Only $0\le d'<i$ occurs, including the seven levels in G.4 for $i=7$.
    For $k>71$ the bounds used here are one by default.
    We give details of the finite checks for the other indices.

    In the ordinary test with $3\le d'\le6$ put $q=3^{d'}$.
    For any $m$ consecutive bins among $R=128$ or $256$, the upper endpoint numerator $b$ in the test is at least $m$ in the chosen orientation.
    Block lengths satisfy $2^t\le\lceil qm/R\rceil\le729$.
    Consequently
    $$
        2^t RV\le(q+R)mV\le985 bV\le b3^k,
    $$
    since $k\ge53$.
    Even the all-zero count therefore passes G3, and G4 is unnecessary.
    Splitting a prefix cannot lower the ceiling of its total length.
    Substitution of the counts $\lceil qm/R\rceil$ in the two weight sums of G.3 gives one after upward rounding and capping, for each of the twelve combinations of $d'$ and the three grids in the code.

    For the simultaneous test G5 with $d'>0$, a sufficient witness is a common offset $Y$ and the phase $7/8$ satisfying
    $$
        8qV2^t <(8r+7)\,3^{k+r_t(Y+3^{k-d'}r)}
        \qquad(0\le r<2q,\ 0\le t\le24).
    $$
    The offsets and the checks are in \texttt{E017Caps.lean}.
    For a subdivision $r=a+3^{d'-d_0}j$ use offset $Y+3^{k-d'}a$ and phase $(a+7/8)/3^{d'-d_0}$.
    The upper endpoint used in each test is at least this large.
    When $d'=0$, use $Y=27$ at the lower site in the final phase interval.
    The upper bound on its weight at endpoint one is one by \eqref{pair}.
    This only uses a phase inside the interval.
    The separate integer check covers $38$ pairs $(d',k)$ at length $22$ and $16$ at length $24$.
    It uses the original rounding procedures extracted from \cite{data}.

    Thus all required class bounds on the filled groups are one.
    Normalization by $\lambda_{ih}\le1$ followed by capping preserves them.
    The mean bound in G.4 also permits the constant one under these class constraints, and no G.6 restriction occurs in these rows.
    The script \texttt{e017\_caps.py} checks the masses and the group indices, including all $552$ filled groups of the seven rows.
    Each word retains its multiplicity.
    We may now use the uniform bounds of input (II) with the original choices in H9.
    No class bound is imposed on the finer allocations $C_i$.
\end{proof}

Define
$$
    \rho(x)=\left\lceil x\frac{693147180560}{693148000000}\right\rceil .
$$
The series for $2\operatorname{arctanh}(1/3)$ through degree $29$ with remainder at most $9/(4\cdot31\cdot3^{31})$ gives $\log 2<0.693147180560$.
Theorem~\ref{finite} and Proposition~\ref{upper} give
\begin{equation}\label{newfirst}
    10^{12}B_1\le\rho(103\,326\,247\,450-1\,140\,506\,447)
            =102\,185\,620\,199.
\end{equation}
We use positivity of the numerical upper bound when replacing the multiplier in \eqref{firstcost}.
The signed sum need not be positive.

\section{The other finite terms}\label{other}

\subsection{Replacement errors}
We detail the smaller allowance used in place of F9.
Keep $4/V$ per advance for the first error.
For the second, write $a=y/3^k$ and let $b$ denote the homogeneous argument after replacement, including the last-exit term F7.
In the comparison in F.3 we have $a\exp(-2k/(3V))\le b\le a$.
Since $g$ has Lipschitz constant at most five,
$$
    |g(a)-g(b)|\le 5ky/(V3^k).
$$
The path weight is bounded by $2W_j(y)/y$ on the relevant support.
The factor $y$ cancels.
Three full periods of length $3^k$ now give an error at most $30k/V$ per sign, since $j\le k$.

For the third error the bound for replacing a restricted past weight is $(j+1)R_j(z)/z^2$ for $z\ge V$.
Retain the factor $g(z/L)$.
For a fixed binary word and $0\le j\le i$, \eqref{pair} gives
$$
    \sum_{z\ {\rm in\ the\ word},\ z\ge V}R_j(z)g(z/L)/z
       \le(\log 2)\,2^{-h}.
$$
Indeed $R_j$ has mean at most one and period dividing $3^i$.
The remaining factor is at most $681/V$.
For given $i,h$ each of the at most $2^h$ words specifies just one $k$.
Counting both signs and retaining the allowance for F.5 gives at most
$$
    \frac{4\cdot680+2\cdot680\cdot30\cdot680+
                2\cdot680\cdot1081\cdot681}{V}+2^{-60}<10^{-12}.
$$

\subsection{Sign of the mean at a change}
At a change $S$ in F.4 let $u,v$ be the old and new normalized weight vectors after repetition to the common width $d$.
Write
$$
    \theta_j=\sum_{l>j}(v_l-u_l),\qquad
    \Phi_i=\sum_j\theta_j(R_{i-jd}-R_{i-(j+1)d}),\qquad
    \mu_i=\av{\Phi_i}.
$$
For $s=S-i$ the test $A_i$ in F.4 satisfies $-a_s\le A_i\le a_s+b_s$.
Writing $-A_i=(2a_s+b_s)Y-(a_s+b_s)$ gives
$$
    -\av{\Phi_i A_i}\le(2a_s+b_s)P_i^+-(a_s+b_s)\mu_i ,
$$
where $P_i^+$ is the upper bound against $[0,1]$-valued tests supplied by H.3.
This also holds for $2a_s+b_s=0$.
In F11 the last coefficient $-\mu_i$ is replaced by an upper bound for $\pos{-\mu_i}$.
Thus we may remove at least
\begin{equation}\label{change}
    d^{-1}\sum_{i<S}(a_s+b_s)\pos{\mu_i}
\end{equation}
from the old bound.
Only a lower estimate of the multiplier is needed in this deduction.

For completeness, the following gives the finite checks.
To compute $\av{R_b}$ use the Pascal recurrence with the opposite barrier $3^j<2^t$ and sum the counts at $t=l_b$ divided by $2^{l_b}$.
For every positive $\mu_i$ used here, $s\ge66$ and $s>d$.
Putting $M_j=\sum_t2^{-t}P(t,j)$, F.4 gives
$$
    b_s\ge0.143840\sum_{j=s-d}^{s-1}M_j .
$$
For $p=s-d$ let the $p$th one occur at time $a$, with $p\le a\le l_{p-1}+1$.
Let $N(a,v)$ count positions
$$
    1\le t_1<\cdots<t_d=v,\qquad
    t_j\le l_{p+j-1}+1-a,\qquad d\le v\le l_d .
$$
It suffices to test the barrier just before each one.
The two procedures for $a_s$ in \cite[F.4]{S} and \cite{data} both pay at least $\log(3^d2^{-v})$ per such word before applying its mass.
For the procedure using a maximum over translations, integrate over the translation.
The resulting integral for $r=3^d2^{-v}$ is
$$
    \int_0^\infty \frac{F(x)-F(x/r)}x\,dx=\log r ,
$$
by truncation and $F=1$ above one.
The other procedure uses an upper bound for $\log\lceil r\rceil$ on a containing collection.
It follows that
$$
    a_s\ge\sum_{a,v}2^{-a-v}P(a-1,p-1)N(a,v)
                  (1.098612d-0.693148v).
$$
Summing \eqref{change} for the $19$ changes through $600$, with the two at $180$ counted separately, and rounding down once gives $12\,508\,668$ in units of $10^{-12}$.
The script \texttt{e011\_changes.py} uses partial sums over the allowed positions.
We omit the change at $679$ for the reason explained next.

\section{Bringing the five averages to a common height}\label{bridge}

We give the comparison from $679$ onwards without using input (IV).
For a periodic function $B$ of mean zero write $\osc(B)=\av{|B|}/2$.
Write $\Delta_i$ for the difference between the projections onto the first $i$ and the first $i-1$ ternary digits, counting from the least significant digit.
For level $b$ and width $d$ the row estimate $\calV_b$ we need is a bound for
\begin{equation}\label{operator}
    \osc\left(\sum_{i=b-d+1}^b q_i\Delta_i W_b\right),
    \qquad 0\le q_i\le1,
\end{equation}
when each positive superlevel set of the coefficients is an interval or empty.
In particular $\Delta_i W_b=W_i-W_{i-1}$ for $i\le b$.
An estimate with larger width also applies by extending the coefficients by zero.

We repeatedly use the following consequence of F3.
For an odd period $q$, restrict a sum to one class modulo $l$, with $l=1,2$ or $4$.
For $U\le X$ and $\lfloor U/(lq)\rfloor\ge1$ we have
\begin{equation}\label{scales}
    \sum_{y\ {\rm in\ class}}\frac{f(y)B(y)}y
          \big(\chi(y/U)-\chi(y/X)\big)
    \le\frac{\osc(B)}l\log
       \frac{\lceil X/(lq)\rceil}{\lfloor U/(lq)\rfloor}.
\end{equation}
In each residue modulo $q$ we have a translated lattice of step $lq$.
Use the positive part of $B$, remove $f$ and clipping, and extend the two scales outwards to integers in lattice units.
The sum of the resulting weights on each translate is the logarithm in \eqref{scales} divided by $lq$, by F3.
The positive part has mean $\osc(B)$.
The argument applies also to $-B$.

\subsection{Changing the height or the depth}
Let $\calH_j$ be the inverse path weight of \cite[F.2]{S}, before replacing the denominator by the endpoint.
It sums $3/(3x+1)$ over paths from odd $x$ with $j$ odd inputs, at all possible terminal times.
For width $20$ write
$$
    \begin{gathered}
        P_b^*=\frac1{20}\sum_{l=b-20}^{b-1}\calH_l,\qquad B_b=W_b-W_{b-20},\\
        L_b^*(X)=\sum_{y\ge1} f(y)P_b^*(y)
                  \big(\chi(y/X)-\chi(Ty/X)\big).
    \end{gathered}
$$
In this section all unlabelled costs are upper bounds in units of $10^{-12}$.
We keep the weights at $600$,
$$
    (329585,305683,179894,113805,71032),
$$
divided by their sum $999999$.
For branch $j=0,\ldots,4$ take one F6 advance from $L_{679-20j}^*(3^{679})$ to $L_{680-20j}^*(3^{680})$.
The boundary term vanishes at these heights.
After the replacements of F.5 the multiplier of $f(y)/(20y)$ is $B_{679-20j}(y)g(y/3^{679})$.
By \eqref{scales} the unscaled cost is at most $(\log 2)\calV_{679-20j}/20$.
We now go to the common value $L_{680}^*(3^{686})$.

For $j=0$ triple the height six times at fixed $b=680$.
Set $D_X(t)=\chi(t/X)-\chi(t/(3X))$.
The recursion
$$
    P_b^*(x)=P_b^*(2x)+\one_{x\equiv2\bmod3}P_{b-1}^*((2x-1)/3)
$$
gives
$$
    L_b^*(3X)-L_b^*(X)
      =\sum_{y\ {\rm odd}}f(y)(P_b^*-P_{b-1}^*)(y)D_X(Ty).
$$
Indeed expand $D_X(Ty)-D_X(y)$ and group by predecessors.
Every predecessor needed on this support exceeds the threshold, so the two values of $f$ agree.
The even contributions cancel.
After replacement we have $B_{679}(y)D_X(3y/2)/(20y)$ times $f(y)$.
With $q=3^{679}$ the two scales $X/(3q),X/q$ are integers.
Each tripling costs at most $(\log 3)\calV_{679}/40$ before scaling.

For $j=1,\ldots,4$ keep $X=3^{680}$ and move from depth $680-20j$ to $674$.
Then take six ordinary advances at shift six.
Their unscaled cost is at most $(\log 2)\sum_{b=674}^{679}\calV_b/20$.
For the fixed-height steps, $P_{b+1}^*-P_b^*=(\calH_b-\calH_{b-20})/20$.
Set $h_*(t)=\chi(3t/2)-\chi(t)$.
The homogeneous expression has coefficient $g(y/X)B_b(y)$ at even $y$ and $-h_*(y/X)B_b(y)$ at odd $y$, after taking out $f(y)/(20y)$.
At the latter sites apply
\begin{equation}\label{firstbit}
    \frac{B_b(y)}y=\frac{B_b(2y)}{2y}
       +\one_{y\equiv2\bmod3}\frac{3B_{b-1}(x)}{3x+1},
       \qquad x=(2y-1)/3 .
\end{equation}
This is the unrestricted recursion of Section~\ref{compute}.
The first term moves to $z=2y\equiv2\bmod4$, and the second to $z=x\equiv3\bmod4$.
In both cases $Tz=y$ and the values of $f$ agree on the support.
After replacing the second denominator and argument, the coefficients at $t=z/X$ are
$$
    \begin{array}{c|l}
        z\bmod4 & \text{coefficient of } f(z)/(20z)\\ \hline
        0 & g(t)B_b(z)\\
        2 & (\chi(t)-\chi(3t/4)) B_b(z)\\
        3 & -(\chi(9t/4)-\chi(3t/2)) B_{b-1}(z).
    \end{array}
$$
In the last line the period is $3^{b-1}$.
With $n=3^{680-b}$, the three pairs of scales in \eqref{scales} are
$(n/4,n/2)$, $(n/4,n/3)$ and $(n/3,n/2)$.
The bound before scaling is therefore
$$
    \frac1{80}\left(
      \calV_b\log\frac{\lceil n/2\rceil(n/3)}{\lfloor n/4\rfloor^2}
      +\calV_{b-1}\log\frac{\lceil n/2\rceil}{n/3}\right).
$$

For $600\le b\le679$ we use the lexicographically least pair of width and upper numerator among the rows of width at least $20$ for that level in \texttt{rows.txt}.
The additional row at $599$ is detailed in Section~\ref{moments}.
In units of $2^{-56}$ the five bounds for the first advance, in order, are
$$
    \begin{gathered}
        3906862096607,\quad4129146757007,\quad4395639996433,\\
        4951374478037,\quad6650054408532 .
    \end{gathered}
$$
Using $0.693148$ for $\log 2$ gives $2\,104\,940$ after averaging.
For the remaining steps to the common height the upper costs of the five branches are
$$
    8\,934\,784,\quad25\,100\,451,\quad45\,453\,204,\quad
    67\,519\,839,\quad93\,764\,001 .
$$
Their weighted mean rounded up is $33\,138\,684$.

\subsection{Combining a change of width with the next advance}\label{width}
From depth $680$ start with the widths of \texttt{plan680} and H.6.5, with height $3^{k+6}$ at level $k$.
The estimates below will also be used with the widths of Section~\ref{windows}.
The first width is $20$.
Fixed multiplication of the heights by $3^6$ preserves the limiting argument in F.5.
At fixed depth all crossing endpoints are scaled by the same constant, leaving the logarithmic ratios unchanged, and the period estimate for passage to fixed depth still has a constant independent of $k$.

Suppose $d_k=d$ and $d_{k+1}=d+1=D'$.
At height $Y=3^{k+1+6}$ put
$$
    A'=W_{k+1}-W_{k-d},\qquad
    B'=\frac1d\sum_{j=k-d+1}^k W_j-W_{k-d}.
$$
Adding one earlier term to the average contributes $-B'/D'$.
The next advance contributes $A'/D'$ times $g$.
With the common factor $f(y)/(D'y)$ removed, the two expressions together are
\begin{equation}\label{combined}
    \begin{cases}
        g(y/Y)(A'-B')(y) & y\ {\rm even},\\
        g(y/Y)A'(y)+h_*(y/Y)B'(y)& y\ {\rm odd}.
    \end{cases}
\end{equation}
The coefficients for $A'-B'$ in \eqref{operator} increase from $0$ to $1$ in steps of $1/d$.
Those for $B'$ decrease from $1$ to $1/d$.
Thus $\calV_{k+1}$ bounds both $\osc(A')$ and $\osc(A'-B')$, and $\calV_k$ bounds $\osc(B')$.

Set $n=729$ and put
$$
    a=\tfrac12\log\frac{n}{\lfloor n/2\rfloor},\quad
    b=\tfrac12\log\frac{\lceil n/2\rceil}{\lfloor n/4\rfloor},\quad
    c=\tfrac14\log\frac{3n+1}{2n}.
$$
Direct use of \eqref{scales} in \eqref{combined} costs at most $(2a\calV_{k+1}+2c\calV_k)/D'$.
If $k>680$ and $d_{k-1}=d_k$, apply \eqref{firstbit} to $B'$ on the odd sites, replacing all the indices in $B'$ by one less in the second branch.
The first branch now gives on $z\equiv2\bmod4$, with $t=z/Y$,
$$
    (g(t)-h_*(t/2))(A'-B')(z)+h_*(t/2)A'(z).
$$
Both multipliers are nonnegative and their scales meet at $n/3$, an integer.
This class and class zero together cost at most $b\calV_{k+1}$ before division by $D'$.
The odd term $gA'$ costs at most $a\calV_{k+1}$.
In class three the scales are $n,3n/2$ at period $3^{k-1}$, so the cost is at most $c\calV_{k-1}$.
This gives the alternative
$$
    ((a+b)\calV_{k+1}+c\calV_{k-1})/D'.
$$
The condition on the preceding width ensures that its row applies.

Rounding $a,b,c$ up in units of $10^{-12}$ gives the respective numerators
$$
    347\,259\,932\,186,\qquad347\,945\,333\,253,\qquad101\,480\,562\,744.
$$
The function \texttt{log\_price} in \texttt{e011\_late.py} checks the logarithms by a series with remainder and an exponential lower bound.
For each width increase with $680\le k\le37398$ replace the original pair
$$
    \frac{0.90}d\calV_k+\frac{0.693148}{D'}\calV_{k+1}
$$
by the smaller applicable estimate.
Every paired advance is used once.
The unpaired last change and the infinite remainder retain their original bounds since $2a+2c<0.90$ suffices for a change alone.
Starting from $1098917992745$ units of $10^{-15}$ in F.5, the calculation uses the second option $2173$ times and saves $133\,089\,415$ units of $10^{-12}$ after rounding down.
This leaves $965\,828\,578$.

\subsection{Errors and total}
At height $X=3^L$, $L\ge679$, on the supports before and after the replacements in the finite joining steps we can take $\delta X/4\le y\le6X$.
In P1 the offset divided by $y$ is at most $4\delta^{-1}2^{-L}$ for depths at most $L$.
The relative error in the reciprocal is at most twice this.
Over the indicated interval $\sum W_j(y)/y\le24/\delta$ by complete periods.
Replacing $Ty$ by its homogeneous part costs at most $4/X$ in the bracket.
For the second branch in \eqref{firstbit} the difference of reciprocals is at most $1/(3x^2)$ and the change in $h_*$ at most $4/X$.
On $\delta X/3\le x\le X$ the sum of absolute values of the difference of densities is at most $2X$ by periodicity.
This costs at most $30\delta^{-2}/X$.
All sites needed for the predecessor identities exceed $V$ wherever the weights are nonzero.

There are fewer than $500$ finite steps, each with error bounded by $10^4\delta^{-2}2^{-679}$.
Reserve one unit of $10^{-12}$ for them.
The additional errors of the second branch in Section~\ref{width} cost less than another unit by the geometric series from $k=680$ on.
The original F.5 errors remain in the F9 allowance.
Thus the cost replacing the change at $679$, its advance and all of F12 is at most
\begin{equation}\label{baseend}
    2\,104\,940+33\,138\,684+965\,828\,578+2=1\,001\,072\,204 .
\end{equation}

\section{Moment bounds and a refinement by entropy}\label{reprice}

\subsection{The moment input and the extra row}\label{moments}
We give the calculation of the additional row at $599$ first, since it is needed even without input (IV).
Let $Q=2^{56}$ for the rest of this section.
Consider \eqref{operator} at width $d$ and put $a=b-d$.
Generate the gaps by fair bits $\epsilon_l$ and let $j_l$ count the ones through time $l$.
For $6\le j\le a$ let $P_j^{[m]}$ denote the density modulo $3^b$ of the subprobability specified by
$$
    C^{[m]}=\sum_{l\le m,\ \epsilon_l=1}3^{j_l-1}2^{-l},
    \qquad j_m=j .
$$
The contribution to $W_b$ is $D_j'P_j^{[m]}$, where $D_j'$ denotes convolution with the law of $3^j2^{-m}\beta'_{b-j}$ for an independent copy.
Use the nondecreasing positive weights $\widetilde H_j$ of H.6.4, measurable on the first $j$ digits.
The bounds H29 and H30 are
\begin{equation}\label{moment}
    \av{\one_{3\nmid y}\widetilde H_j}<1.282,\qquad
    \av{(P_j^{[m]})^2/\widetilde H_j}
       \le L_j=3^b2^{-m}U(m,j)+V(m,j).
\end{equation}
The notation $V(m,j)$ for the second moment input will only be used with two arguments.

The functions \texttt{moments} and \texttt{first\_price} start from the two upper vectors at $m=144$ in \texttt{kernels.json}.
Apply the Pascal averaging in H31 and round upwards in units of $1/Q$.
For the second vector, through time $1400$ or the last required time if earlier, add at $j\ge1$
$$
    \frac{4\binom{m-1}{j-1}}{3\cdot2^m}\min(1,3^j2^{-m}).
$$
Indeed, a last one adds $2\cdot3^{j-1}2^{-m}$ to twice the offset, and the denominator is at least $\max(1,3^j2^{-m})/2$.
Subsequent increments together cost at most $2(0.966)^{1400}/0.034<1/Q$ by H.6.4.
Add one grid unit to each second moment bound evaluated after that time.
Write $\ell_j$ for an upper integer for $QL_j$.

For a ternary unit $\xi$ let
$$
    \varphi_i(\xi)=\E \exp(2\pi\mathrm i\,(\xi\beta_i\bmod 3^i)/3^i).
$$
Write $e_i$ for the H26 scales, constant at $u=1/40000$ from $94$ on.
H26 gives $\sum_{i\in I}|\varphi_i(\xi)|^2/e_i^2\le4.351$ on every interval of at most $256$ consecutive indices from $12$ onwards.
At $b=599$ take $d=20$, $m=\lceil599\log_2 3\rceil+1$ and $360\le j\le555$.
For this interval the bound for $Q$ times \eqref{operator} is
$$
    1+\left\lfloor\sqrt{\left\lfloor
        \frac{641}{2000}\,4.351\, Q\sum_{j=360}^{555}
                   \ell_j e_{580-j}^2\right\rfloor}\right\rfloor
$$
plus the upper binomial masses outside it, also in units of $1/Q$.
Here and below the full mass bound follows by integrating the coefficient superlevel sets in \eqref{operator}.
Each interval gives a difference of two projections, both preserving the mass of a positive submeasure.
The calculation gives the last of the five numerators in Section~\ref{bridge}.

For clarity, the weighted argument behind the square root is as follows.
Let $\mathcal Q$ denote the operator in \eqref{operator}, and let $I$ be an interval of retained $j$.
Pair $\mathcal Q\sum_{j\in I}D'_jP_j^{[m]}$ with $|v|\le\one_{3\nmid y}$, which suffices by support.
For arbitrary $\tau_j>0$, Cauchy--Schwarz and \eqref{moment} bound the square of the pairing by
\begin{equation}\label{weighted}
    \left(\sum_{j\in I}\tau_j L_j\right)
    \sum_{j\in I}\tau_j^{-1}
       \av{\widetilde H_j |(D'_j)^*\mathcal Q^*v|^2}.
\end{equation}
Decompose the weights into the first weight and their successive nonnegative increments as in \cite[Lemma 6]{S}.
For an increment at depth $h$, work in each class modulo $3^h$ and keep only $j\ge h$.
The operators preserve the classes.
A character of order $3^{i-h}$ there, for $i>a$, has multiplier of modulus
$q_i|\varphi_{i-j}(2^{-m}\xi)|$ for the same unit $\xi$ as $j$ varies.
Indeed the shift in the class is $3^{j-h}2^{-m}\beta'_{b-j}$, and the first $i-j$ digits suffice.
Lower orders are annihilated.
For $b=599$ take $\tau_j=e_{580-j}^2$.
Since $i-j\ge580-j\ge25$ and the scales are nonincreasing, H26 bounds the multiplier sum in the second factor by $4.351$.
Parseval on each class and summation of the increments contribute at most the factor $1.282$.
Passing to half the first norm gives $1.282/4=641/2000$.

\subsection{A bound for a single digit}
The remainder of this section is used only with input (IV).
We adapt the digit bias and decoding argument of \cite[proof of Theorem B]{Leen}, using the sum of the gaps as an observation as in \cite{Obs}.
We retain a quotient in the decoding, which permits a cutoff below the typical numerator size.

For a probability vector $v$ on three digits put
$$
    B(v)=\left|\sum_{j=0}^2v_j e^{2\pi\mathrm i j/3}\right|^2
       =\tfrac32\sum_j(v_j-1/3)^2 .
$$
Write $X_{r,n}=\beta_r\bmod3^n$ and $b_r(k)$ for the expectation of $B$ of the conditional distribution of digit $r+k$ given $S_r,X_{r,r+k-1}$.
Digits are numbered from one.
The identity $\beta_{r+t}=\beta_r+3^r2^{-S_r}\beta'_t$ gives
\begin{equation}\label{product}
    b_{r+t}(k)\le b_r(t+k)b_t(k)\le b_t(k).
\end{equation}
Indeed, condition on the two sums and on the two lower residues, of lengths $r+t+k-1$ and $t+k-1$ respectively.
These determine the original conditioning data.
The next digits are conditionally independent and combine by a known carry and a unit multiplier.
The squared Fourier moduli multiply.
Now use convexity of $B$ and independence of the two blocks.

For the uniform law $U_3$ and relative entropy in nats we use
\begin{equation}\label{bias}
    B(v)\le\frac3{4\log 2}\KL(v\Vert U_3)\le1.08203\KL(v\Vert U_3).
\end{equation}
To verify it, minimize $\KL(v\Vert U_3)-2\log 2\sum_j(v_j-1/3)^2$.
A zero coordinate cannot minimize, by transferring a small positive mass to it.
The multiplier equation $\log v_j-4v_j\log2=\mathrm{const}$ allows at most two values.
For $(x,(1-x)/2,(1-x)/2)$ the difference is
$\KL_{\rm Ber}(x\Vert 1/3)-3\log2\,(x-1/3)^2$.
It and its derivative vanish at $1/3$ and $2/3$.
The second derivative $1/(x(1-x))-6\log2$ is positive at both and changes sign twice between them.
This proves \eqref{bias}.

Take $N=500,505,\ldots,1800$, $94\le K\le\lfloor N/4\rfloor$ and $R=N-K$.
Let $c_R$ be the upper bound in thousandths for $\tfrac12\log(2\pi e(2R+1/12))$ computed in \texttt{cuts}.
It bounds the entropy of $S_R$, by adding an independent uniform variable on $[0,1]$ and using the Gaussian entropy bound at this variance.
\begin{lemma}\label{entropy}
    For these parameters, $\sum_{k=94}^K b_R(k)\le D_{N,K}$, where
    $$
        D_{N,K}=1.08203\left(c_R+1.273+
        0.693148\,\E\pos{317N/200+4-S_R}\right).
    $$
\end{lemma}
\begin{proof}
    The total conditional entropy deficit for the first $N$ digits given $S_R$ is $N\log3-\mathrm H(X_{R,N}\mid S_R)$.
    The chain rule and \eqref{bias} allow us to discard the first ten digits after deducting their unconditional deficit.
    We use the two bounds
    \begin{equation}\label{small}
        10\log3-\mathrm H(X_{10,10})>1.06143,\qquad
        \E\sqrt{\beta_R}<2.309 .
    \end{equation}
    We give their checks below.

    Given $S_R=s$, the numerator $c=2^s\beta_R$ is odd.
    The recurrence $c_r=3^{r-1}+2^{a_r}c_{r-1}$ for $r\ge2$, with $c_1=1$, recovers the gaps in reverse order by taking the dyadic valuation after subtraction.
    The sum recovers $a_1$.
    The residue $X_{R,N}$ and $s$ determine $c\bmod 2\cdot3^N$.
    Thus it suffices to supply $Z=\lfloor A_s\beta_R\rfloor$, $A_s=2^{s-1}/3^N$.
    The word entropy is $2R\log 2$.
    Consequently
    $$
        \mathrm H(X_{R,N}\mid S_R)\ge2R\log2-c_R-\mathrm H(Z\mid S_R).
    $$
    At given $s$ compare the law of $Z$ with probabilities proportional to $\exp(-\lambda\sqrt{l/A_s})$ on the nonnegative integers, where $\lambda=7/8$.
    The normalizing sum is at most $1+2A_s/\lambda^2$ by integration.
    The expected exponent cost is bounded by $\lambda\E\sqrt{\beta_R}$.
    Put $t=N\log3-s\log2$ and use $\E S_R=2R$.
    After adding $t$ to the logarithm of the normalization bound, we obtain
    $$
        \log(\lambda^{-2}+e^t)
        \le \log(64/49+1/16)+\pos{t+4\log2}.
    $$
    The constant on the right is less than $0.314$.
    Now $2.309\cdot7/8+0.314-1.06143<1.273$ and $3^{200}<2^{317}$, proving the result.
\end{proof}

Here are details for \eqref{small}.
The first ten digits have the law of $X_{10,10}$.
Starting at mass one at zero, expand the first gap at each level, keeping gaps through $72$ and rounding each contribution down in units of $2^{-72}$.
This gives a subprobability $\nu$ supported and positive on the units.
The derivative of $x\log(3^{10}x)$ exceeds $-50$ for $x\ge2^{-72}$.
Thus subtracting $50(1-\sum\nu_x)$ from $\sum\nu_x\log(3^{10}\nu_x)$ suffices.
Factoring out powers of two and using three positive terms of the series for $2\operatorname{arctanh}((z-1)/(z+1))$ on $1\le z<2$ gives the lower bound $1.061433$.

For $X=\beta_\infty$ the square-root moment is finite by subadditivity, since $\sqrt3\,\E 2^{-a_1/2}=\sqrt3/(2\sqrt2-1)<1$.
Conditioning on the first bit gives the distributional identity $X=(B_0+3^{B_0}X')/2$ with an independent fair bit $B_0$ and copy $X'$.
It follows that
$$
    (2\sqrt2-1-\sqrt3)\E\sqrt X
       =\E(\sqrt{1+3X}-\sqrt{3X}).
$$
The integrand decreases.
Couple the stationary chain with a chain started at zero on the grid $j/256$, using the two index maps
$\lfloor j/2\rfloor$ and $\min(25600,\lfloor(3j+256)/2\rfloor)$.
The latter chain stays below the former.
Counting the two successors for $128$ steps and rounding square roots outwards in units of $10^{-6}$ gives $\E\sqrt{\beta_R}\le\E\sqrt X<2.309$.
The two checks are \texttt{deficit} and \texttt{root\_moment} in \texttt{e010\_mining.py}.

For $s\ge95$ let $\alpha_s$ be the minimum of one and the upper roundings to $10^{-8}$ of $D_{N,K}/(K-93)$ for $N\le s$ on the above grid.
For reproducibility, $\texttt{cuts}$ bounds the exponential of $2c_R$ from below by its degree $48$ Taylor polynomial, using $\pi<22/7$ and $e<2.719$.
For $y=317N/200+4$ and $Z'\sim\mathrm{Bin}(\lfloor y\rfloor,1/2)$,
$$
    \E\pos{y-S_R}=(y-2R)\Prob(Z'\ge R)+R\Prob(Z'=R).
$$
This follows by summing $t\Prob(S_R=t)=2R\Prob(S_{R+1}=t+1)$.
For example $\alpha_{1000}=0.09436809$.

\subsection{A common frequency}
Here is the exact additional input (IV).
For every unit $\eta$, the stopping calculation of \cite[H.6.1]{S} provides $23\le h\le94$ such that
\begin{equation}\label{stop}
    \begin{split}
        &\sum_{t=1}^{s_h}|\varphi_h(2^{-t}\eta)|^2\le8.70u^2,\\
        &s_h=\min\{s:\Prob(\mathrm{Bin}(s,1/2)<349-h)<2^{-56}\}.
    \end{split}
\end{equation}
The first inequality uses the preceding columns of H27, dropping a nonnegative term.
For the lower endpoint $23$ we use the absence of earlier stops reported in \texttt{terminal\_joint.txt}.
The supplement checks the aggregate data and the binomial tails.
It does not rerun the spectral search.

\begin{lemma}\label{strip}
    Assuming H26 and \eqref{stop}, for any interval $I$ of at most $292$ consecutive integers from $95$ onwards, any $95\le s_n'\le n$ and any common unit $\xi$,
    $$
        \sum_{n\in I}\frac{|\varphi_n(\xi)|^2}{\alpha_{s_n'}}\le4.351u^2 .
    $$
\end{lemma}
\begin{proof}
    For $n\ge N$ choose $k$ between $94$ and $K$ with $b_R(k)\le D_{N,K}/(K-93)$ and put $r=n-k$.
    Average over the last $k$ gaps, then condition on $S_r,X_{r,n-1}$.
    The second factor is $\varphi_k(2^{-S_r}\xi)$, and the squared modulus of the conditional mean of the first factor is the digit bias in \eqref{product}.
    Cauchy--Schwarz gives
    $$
        |\varphi_n(\xi)|^2
         \le b_r(k)\E|\varphi_k(2^{-S_r}\xi)|^2
         \le b_R(k)\E|\varphi_k(2^{-S_r}\xi)|^2 .
    $$
    Jensen's inequality removes $k-94$ more gaps.
    The independent gap sums then have the combined law of $S_{n-94}$.
    Minimizing or using Jensen directly for coefficient one gives
    $$
        |\varphi_n(\xi)|^2\le
           \alpha_{s_n'}\E|\varphi_{94}(2^{-S_{n-94}}\xi)|^2.
    $$
    Expose the first $\min I-95$ gaps in common.
    At the resulting frequency $\eta$ take the same stop $h$ for the whole interval.
    Removing $94-h$ more gaps by Jensen leaves the sum of
    $\E|\varphi_h(2^{-S_{94-h+i}}\eta)|^2$ for $1\le i\le |I|$.
    For each $t\ge1$ the total weight of $t$ is at most $\sum_{r\ge1}\Prob(S_r=t)=1/2$.
    Hence the terms through $s_h$ cost at most $4.35u^2$ by \eqref{stop}.
    The remaining cost is bounded by H26 by
    $$
        4.351e_h^2\sum_{i=1}^{292}\Prob(\mathrm{Bin}(s_h,1/2)<94-h+i).
    $$
    Dividing by $u^2$ gives less than $0.000974$ at every reported stopping depth by the integer check \texttt{joint} in \texttt{e010\_mining.py}.
\end{proof}

\subsection{Overlapping intervals}
Put $w_0=292$.
For $5800\le b\le13000$ use $d=780$ and $m=\lceil b\log_2 3\rceil+8$.
Keep the interval $I$ given by $|j-\lfloor m/2\rfloor|\le\lfloor\sqrt{11m}\rfloor$.
It has at least $w_0$ indices, and $j\ge6$, $a+1-j\ge95$ throughout.
Write $\alpha(j)=\alpha_{a+1-j}$.
For nonnegative weights $\lambda_z$ on intervals $[z,z+w_0-1]$ set
$$
    H_j^*=\sum_{z=j-w_0+1}^j\lambda_z>0\quad(j\in I),
    \qquad\Lambda=\sum_z\lambda_z .
$$
Apply \eqref{weighted} with $\tau_j=\alpha(j)/H_j^*$.
For each weight increment and character, the intersection of one interval with $I$ and $j\ge h$ is still an interval.
Use Lemma~\ref{strip} with $n=i-j$ and $s_n'=a+1-j$ on it.
Summing the weighted estimates yields
\begin{equation}\label{overlap}
    \osc\left(\mathcal Q\sum_{j\in I}D'_jP_j^{[m]}\right)^2
    \le\frac{641}{2000}\,4.351u^2\Lambda
       \sum_{j\in I}\frac{\alpha(j)L_j}{H_j^*}.
\end{equation}

Here are the exact choices used to turn \eqref{overlap} into a numerical bound.
Put $S=10^8$, $r_j=1+\lfloor\sqrt{\ell_j S\alpha(j)}\rfloor$ and $T_p=\sum_{j\in I,\ j\equiv p\bmod w_0}r_j$.
Let $C_j$ be the fraction of $T_{j\bmod w_0}$ accumulated through index $j$, with zero before $I$.
Take $\lambda_z=\pos{C_z-C_{z-1}}$ for $z\in I$ and zero otherwise.
Then $H_j^*\ge C_j-C_{j-w_0}=r_j/T_{j\bmod w_0}$, so the sum on the right in \eqref{overlap} is at most $\sum_p T_p^2/(QS)$.
For $c_z=\lfloor QC_z\rfloor$ we have $Q\Lambda\le M=Q+\sum_{z\in I}\pos{c_{z-1}+1-c_z}$, by summing the decreases.
Thus in grid units a sufficient upper numerator is
$$
    1+\left\lfloor\sqrt{\left\lfloor
       \frac{641\cdot4351\,M\sum_p T_p^2}
            {2000\cdot1000\cdot40000^2\,S}
    \right\rfloor}\right\rfloor
$$
plus the masses outside $I$.
Use $\lceil QU(m,j)/256\rceil$ with the already upward rounded moment in the first term of $\ell_j$.
Choosing the smaller of this entire bound and the old one improves all $7201$ rows.
The sum of decreases of the numerators is $7\,079\,562\,158\,601\,785$.

On this interval $d_b=d_{b+1}=780$.
At its entrance the paired advance at $5800$ has coefficient $2a$ or $a+b$ in the notation of Section~\ref{width}, both at least $0.693148$.
We decrease only the part with multiplier $0.693148$, keeping the old estimate for the excess.
Hence \eqref{baseend} can be reduced by
$$
    \left\lfloor
       \frac{693148\cdot10^6}{780 Q}\,7\,079\,562\,158\,601\,785
    \right\rfloor=87\,308\,798 .
$$
This gives $913\,763\,406$ for the entire terminal contribution.

\section{Counting pairs in a different order}\label{packing}

In the second moment in \eqref{moment} the weight depends on the first $j$ ternary digits and the squared density counts ordered pairs of binary words.
In \cite[(8)]{S} words in one class are ordered by the real value of their offset.
A pair can equally well be charged to either of its members.
We give an order which sometimes places a whole interval of offsets ahead of a smaller one.
All costs of the resulting gaps in the order will be included.

\subsection{Ranks on a translated lattice}

Keep $Q=2^{56}$.
For $680\le b\le37399$ use the same width $d=d_b$ as in Section~\ref{width} and put
$$
    q=3^b,\qquad m=\lceil\log_2 q\rceil+c,\qquad A=q2^{-m}\le2^{-c}.
$$
The offset parameter $c$ changes the number of bits exposed in the estimate of the operator, leaving the operator itself fixed.
For the bits of Section~\ref{moments} abbreviate $C_t=C^{[t]}$, $P_j=P_j^{[m]}$ and set
$$
    G_t=3^{j_t}2^{-t},\qquad C_t=\sum_{s=1}^t\epsilon_sG_{s-1}/2,
    \qquad p_j=\av{P_j}=2^{-m}\binom mj .
$$
Here $G_0=1$ and $C_0=0$.
Read $C_t$ both as a real number and as a residue modulo odd integers.

Fix $6\le j\le b$ and a residue $y\bmod q$.
Let $l$ count the words with $j_m=j$ and $C_m\equiv y\bmod q$.
We extend the definition of $P_j$ to all these $j$, so $P_j(y)=Al$.
Their offsets are distinct points of one translated lattice of step $A$.
Indeed if two words differ last at position $s$, the terms after $s$ agree since the total counts agree.
In $2^m C_m$ the difference at $s$ has dyadic valuation $m-s$ and all earlier terms are divisible by $2^{m-s+1}$.
The lattice assertion follows by taking residues of the integers $2^m C_m$.

For any strict ordering of these words let $r_x$ be the number of words preceding $x$.
Counting unordered pairs gives
\begin{equation}\label{rankpair}
    \sum_x(1+2r_x)=l^2 .
\end{equation}
In increasing order of $C_m$, one has $Ar_x\le C_m(x)$.
For a different order we need a signed correction to this inequality.

Divide $[0,12)$ into $N$ intervals $I_i=[iw,(i+1)w)$, $w=12/N$.
Order the intervals by a permutation of ranks $\pi_i$ from $0$ to $N-1$, chosen for each unit modulo $3^8$.
Keep the natural order within each interval and place $[12,\infty)$ last, also in increasing order.
Write $\nu(S)$ for the number of maximal runs of consecutive integers in a finite set $S$, with $\nu(\varnothing)=0$.
Put
$$
    \begin{aligned}
        u_i&=\nu\{t<i:\pi_t>\pi_i\}+\nu\{t>i:\pi_t<\pi_i\},\\
        v_i&=\nu\{t:\pi_t<\pi_i\}-\one_{\{i>0,\ \pi_{i-1}<\pi_i\}},\\
        \delta_i'&=2w(\pi_i-i)+2^{1-c}\min(u_i,v_i).
    \end{aligned}
$$
Write $\delta'(x)=\delta_i'$ at $C_m(x)\in I_i$ and zero beyond the last interval.

\begin{lemma}\label{rankbound}
    For every such ordering,
    $$
        2Ar_x\le2C_m(x)+\delta'(x).
    $$
\end{lemma}
\begin{proof}
    Insert all missing points of the lattice on the nonnegative axis.
    This can only increase the number preceding the point $C=C_m(x)$.
    On the complete lattice the count in a half-open interval differs from its length divided by $A$ by at most one.
    In an interval ending at $C$ with $C$ excluded, the count is at most that quotient.

    For $C\in I_i$ start with $[0,C)$ and delete the skipped runs on the left, adding the earlier runs to the right.
    The change in length is $w(\pi_i-i)$, with at most $u_i$ unit errors.
    Filling the lattice first justifies the lower bound on each deleted count.
    Alternatively count the runs of preceding intervals together with $[iw,C)$.
    The latter piece absorbs the run ending at $i-1$ if present and its right endpoint costs no error.
    This gives the same total length with at most $v_i$ errors.
    Taking the lesser estimate and using $A\le2^{-c}$ proves the assertion.
    For $C\ge12$ the preceding set is unchanged.
\end{proof}

For example, for $y=1\bmod3^8$, $c=8$ and $w=1/8$ the first nine ranks in the certificate are $8,5,6,4,3,0,2,1,7$.
The interval $[5/8,6/8)$ comes first and has correction $-5/4$.
Moving $[0,1/8)$ back by eight places costs $2+1/128$.
The two corrections will be weighted separately.

\subsection{A signed change in the moment}

We recall the precise weight from \cite[\S2.2 and H.6.4]{S}.
Let $H_j(y)$ be the supremum of $1$ and the values $3^i2^{-t_i}$ over gap words ending with their $i$th one at $t_i$, where $1\le i\le j$ and $C_{t_i}\equiv y\bmod 3^i$.
This includes $H_0=1$.
For $j\ge6$ use $\widetilde H_j=H_j+\gamma_6$, where $256\gamma_6$ is the table in \texttt{gamma.json} of \cite{data}.
The table vanishes on multiples of three, sums to zero over a period $3^6$ and has minimum at least $-128$ in those integer units.

For $r=j_{25}$ put
$$
    \begin{aligned}
        K_{25}&=\max\left(\max_{0\le s\le25}G_s,\ H_{\min(r,14)}(C_{25})\right),\\
        K_t&=\max(K_{t-1},G_t)\quad(t>25),\\
        W'_t&=K_t+\eta,\qquad
        \eta=\begin{cases}\gamma_6(C_{25})&r\ge6,\\-1/2&r<6.\end{cases}
    \end{aligned}
$$
For $6\le j_m=j\le b$, the lower digits already present are preserved and each new maximum of $G_t$ is attained at a one.
Consequently $1/2\le W'_m\le\widetilde H_j(C_m)$.
The expression $L_j$ in \eqref{moment} before rounding is
$$
    L_j=\E\big[\one_{\{j_m=j\}}(A+2C_m)/W'_m\big].
$$

\begin{proposition}\label{newmoment}
    The weighted second moment is at most
    \begin{equation}\label{signedmoment}
        \av{P_j^2/\widetilde H_j}
        \le L_j+\E\big[\one_{\{j_m=j\}}\delta'/W'_m\big].
    \end{equation}
    In the first factor of \eqref{weighted} for $6\le j\le b-d$ we may further subtract $500p_j^2/641$ from this bound.
\end{proposition}
\begin{proof}
    In each class apply \eqref{rankpair} and Lemma~\ref{rankbound} to $Al^2$.
    Divide by the common $\widetilde H_j(y)$ and multiply by $2^{-m}=A/q$.
    The numerator $A+2C_m(x)+\delta'(x)$ of each term is at least $A(1+2r_x)>0$.
    Hence we may decrease its denominator to $W'_m(x)$.
    Summing and only then separating the correction gives \eqref{signedmoment}.
    Applying the denominator change to a negative correction alone would reverse the required inequality.

    For the second assertion put $Z_j=\one_{3\nmid y}\widetilde H_j$.
    It depends on the first $j$ digits, so $D'_j$ leaves it fixed and $\mathcal Q$ annihilates it.
    In the pairing replace $P_j$ by $P_j-(500/641)p_j Z_j$.
    Since $P_j$ is supported on units and $\av{Z_j}\le641/500$ by H29,
    $$
        \av{(P_j-(500/641)p_j Z_j)^2/\widetilde H_j}
        \le\av{P_j^2/\widetilde H_j}-\frac{500}{641}p_j^2 .
    $$
    This changes only the first factor of \eqref{weighted}.
    When using the full mass instead, we retain the original positive submeasure.
\end{proof}

\subsection{An upper bound for the signed correction}\label{signedcalc}

We give the finite procedure for \eqref{signedmoment}.
Use $N=48$ for $c=3,4$ and $N=96$ for $c=6,8$.
Since $v_i\le N/2$, we have $|\delta'|\le30$ and $|\delta'/W'_m|\le60$.

\smallskip
\noindent\emph{Choice of order.}
For each of the $4374$ unit classes modulo $3^8$, use all length-$25$ prefixes with at least eight ones in that class.
For each prefix use the sixteen trial points $C_{25}+G_{25}x$, where $16x$ runs over
$$
    2,5,8,11,15,20,25,32,41,52,68,90,125,186,320,960 .
$$
Give the interval of each trial point below $12$ the weight $\lfloor 2^{26}/W'_{25}\rfloor$, adding weights on the same interval.
For each divisor $k$ of $N$, sort the consecutive blocks of $k$ intervals by decreasing total weight, breaking ties in the original order.
Keep the permutation of least weighted sum of corrections, testing $k$ in increasing order and keeping the first minimum.
This includes the original order for $k=N$.
The trial points serve only to select permutations.
Lemma~\ref{rankbound} holds for every permutation, and the next calculation bounds all continuations.

\smallskip
\noindent\emph{The first 25 bits.}
Write $C_m=C_{25}+G_{25}x$, with $x$ the offset of the remaining bits.
When $r=j_{25}<8$, replace $\delta_i'$ by its maximum over all classes consistent with the first $r$ digits, including zero as an option when $r=0$.
This bounds the required correction even if fewer than eight ones occur in all, since with $j_m=j$ the class of $C_m$ is still one of the extensions.
For $C_m\in I_i$ an upper bound for the ratio in \eqref{signedmoment} is
\begin{equation}\label{ratiosigned}
    \begin{cases}
        \delta_i'/(K_{25}+\eta),& \delta_i'\ge0,\\
        \delta_i'/\big(\max\{K_{25},G_{25}+(i+1)w-C_{25}\}+\eta\big),
           & \delta_i'<0 .
    \end{cases}
\end{equation}
For a positive numerator use monotonicity of $K_t$.
For a negative one sum $G_t-G_{t-1}\le C_t-C_{t-1}$ from $26$ up to any time at most $m$.
This gives the required upper bound on the denominator.
Beyond the last interval use zero.

Use a grid of $64$ equal cells on $[0,1)$, $64$ on each $[2^h,2^{h+1})$ for $0\le h<84$, and one cell on $[2^{84},\infty)$.
For each prefix and each cell $I$ of $x$ take the largest applicable bound in \eqref{ratiosigned}, allowing both adjacent values at a boundary.
Multiply by $2^{-25}$ and round up to a multiple of $2^{-50}$.
Sum over the prefixes with $r$ ones to obtain $F_{0,r}(I)$.
These upper bounds also define a function of the prefix and $x$ when the final count is outside the range in which \eqref{signedmoment} is used.

The heights to depth $14$ can be computed exactly.
For $H_k(y)$ take the maximum of one and
$$
    3\cdot2^{-t} H_{k-1}((2^t y-1)/3),\quad
    2^t y\equiv1\bmod3,\quad 2^{t+k-1}<3^k .
$$
This follows by splitting off the first gap $t$.
All other gaps give at most one since $H_{k-1}\le(3/2)^{k-1}$.
Any record above one with at most $14$ ones occurs by time $22$.
The grid $2^{-25}$ therefore suffices for these heights.

\smallskip
\noindent\emph{The next 700 bits.}
Prepending one bit to a suffix of offset $x$ gives
$\phi_0(x)=x/2$ or $\phi_1(x)=(1+3x)/2$.
Write $\lceil z\rceil_*$ for upward rounding to the grid $2^{-50}$.
Use zeros for impossible counts and put
\begin{equation}\label{gridstep}
    F_{t,j}(I)=\left\lceil\frac12\sum_{\epsilon=0}^1
         \max_{J\cap\phi_\epsilon(I)\ne\varnothing}
             F_{t-1,j-\epsilon}(J)\right\rceil_* .
\end{equation}
For any remaining offset $x\in I$, this bounds the average over the first $25+t$ bits with the indicator of exactly $j$ ones.
Indeed condition on the last of the $t$ additional bits and apply the preceding bound on the cell containing $\phi_\epsilon(x)$.
This proves the assertion by induction.

\smallskip
\noindent\emph{The remaining bits.}
At length $725$ take, separately for every $j$, the maximum over cells meeting $[0,2^{62}]$.
For comparison the sums of the resulting $726$ numerators in units of $2^{-50}$ are
$$
    \begin{array}{c|r@{\qquad}c|r}
        c &\text{sum}&c&\text{sum}\\ \hline
        3&-194\,320\,773\,014\,392 & 6&-287\,562\,823\,829\,226\\
        4&-228\,569\,322\,557\,904 & 8&-301\,157\,811\,405\,116
    \end{array}
$$
Keep the vectors themselves and apply Pascal averaging over the remaining $m-725$ bits with upward rounding in units of $1/Q$.
To see why this is valid, fix the entire remaining word.
If its offset is at most $2^{62}$, use the cell maximum at the complementary count of ones.
The resulting bound depends on the count in that word alone, so averaging it gives the binomial convolution.
No independence between its count and its offset is needed.

For larger offsets the error at a fixed final count is at most $120$, since the actual contribution is at most $60$ and the bound used is at least $-60$.
As $\E G_t=1$, the mean offset of the last $m-725$ bits is $(m-725)/4$.
By Markov's inequality it suffices to add
$$
    \left\lceil\frac{128mQ}{4\cdot2^{62}}\right\rceil=\lceil m/2\rceil
$$
to each numerator.
Take the minimum with zero, since the original order always gives correction zero.

\subsection{From corrected moments to a cost}\label{reordercost}

Use all four choices of $c$ below $5800$ and just $c=8$ from $5800$ on.
Starting with the moment calculation of Section~\ref{moments}, bound $A$ above by $\lceil QA\rceil/Q$ in the first range and by $1/256$ thereafter.
Let $u_j'$ be the upper numerator for $Qp_j$ from Pascal averaging starting at $144$.
Its error is at most $m+1$, since each step averages the preceding errors and adds at most one.
To the upper numerator for $QL_j$ add the nonpositive correction of Section~\ref{signedcalc} in grid units and subtract
$$
    \left\lfloor\frac{500\max(0,u_j'-m-1)^2}{641Q}\right\rfloor .
$$
Write $\ell_j'$ for the result, checked to be nonnegative.
The subtraction is used only in the moment estimate for $j\le b-d$.

Keep $|j-\lfloor m/2\rfloor|\le\lfloor\sqrt{\lambda m}\rfloor$, with $\lambda=11$ through $13000$ and $10$ thereafter.
These counts lie in $[6,b]$.
Outside this range use the full masses.
For the remaining counts put $s=b-d+1-j$.

\begin{enumerate}
    \item For $680\le b<5800$ pay the full mass if $s<12$ or $u_j'<32$.
    Group the other counts by $\lfloor(j-\lfloor m/2\rfloor+128)/256\rfloor$.
    In one group set
    $$
        h_j=\left\lceil Q\frac{641}{2000}\,4.351\,\ell_j' e_s^2\right\rceil .
    $$
    For any subset the argument following \eqref{weighted} gives an upper cost $\sqrt{\sum h_j}$ in units of $1/Q$, summing over that subset.
    Indeed the indices $i-j$ still lie in an interval of length at most $256$, and omitted terms in H26 are nonnegative.
    Sort by the triples $(\lfloor h_j/u_j'\rfloor,u_j',h_j)$ and try every initial segment, including the empty one, paying full masses for the rest.
    \item For $5800\le b\le13000$ we have $s\ge95$.
    With (IV) use \eqref{overlap} with the same rule for choosing the weights, replacing $\ell_j$ by $\ell_j'$.
    \item For $13001\le b\le37399$ we again have $s\ge95$.
    The extra pointwise estimate, H28 of \cite{S}, is
    \begin{equation}\label{pointwise}
        |\varphi_n(\xi)|\le u\min(1,(425/n)^{5/2})
        \qquad(n\ge94,\ 3\nmid\xi).
    \end{equation}
    In \eqref{weighted} take a single $j$ and use $i-j\ge s$.
    In grid units the cost is at most the lesser of $u_j'$ and
    $$
        \sqrt{\ell_j'\left(\frac{641 Q}{2000\cdot40000^2}
                   \min(1,(425/s)^5)\right)} .
    $$
    Round the factor in parentheses up to the grid $2^{-72}$.
\end{enumerate}
For square roots of nonnegative $x$ the program uses $1+\lfloor\sqrt{\lfloor x\rfloor}\rfloor$.
Retain the original estimate if it is better or if the additional input for a range is omitted.

Let $x_b$ be the old numerator in units of $1/Q$ and $z_b$ the least available one, including $x_b$.
In the middle range, when using (IV), $x_b$ already includes the improvement of Section~\ref{reprice}.
For a set $J$ of levels treated above the additional deduction is
\begin{equation}\label{packgain}
    \left\lfloor\sum_{b\in J}
          \frac{693148000000(x_b-z_b)}{Qd_b}\right\rfloor .
\end{equation}
Indeed, for a paired advance the coefficient before division by $d_b$ in Section~\ref{width} is $2a$ or $a+b$ in the notation of that section.
Both are at least $0.693148$.
Keep the old choice of estimate, the old price for the excess and every other term of the pair.
This also accounts for the change at $5799$ without deducting any part twice.
The last change and the infinite remainder are untouched.

For these fixed widths, changing the exposure lengths and using the groups above without the moment corrections gives zero gain over the previous estimates on all $36\,720$ levels.
The new ordering gives $34\,307\,254$ units, rising to $35\,553\,356$ with the subtraction in Proposition~\ref{newmoment}.
The values $c=3,4,6,8$ are selected on $35$, $179$, $1050$ and $35\,304$ levels respectively, with $152$ old prices retained.
Table~\ref{newbills} gives the deductions for each choice of external inputs.

\section{Splitting a count among short intervals}\label{windows}

We first give the estimate for a fixed test.
This allows us to split a contribution without changing the test from one interval to the next.
We then apply the estimate at new widths and compare the two sums of costs.

\subsection{A finite inequality}
Let $J$ be a nonempty finite interval of integers, $W=256$ and $Q=2^{56}$.
Call a set short if it lies in an interval of $W$ consecutive integers.
Write $[j]$ for the residue of $j$ modulo $W$ in $\{0,\ldots,W-1\}$.
Suppose $r_j>0$, $\eta_j\in\mathbb R$ and $K\ge0$ satisfy
\begin{equation}\label{windowlocal}
    \left(\sum_{j\in J}\lambda_j \eta_j\right)^2
    \le K\sum_{j\in J}(\lambda_j r_j)^2
\end{equation}
for nonnegative $\lambda_j$ with short support.
In a short set the indices occupy distinct residue classes.
This suggests collecting the $r_j$ in columns according to $[j]$.
Put
$$
    T_p=\sum_{\substack{j\in J\\ j\equiv p\bmod W}}r_j,\qquad
    S=\sum_{p=0}^{W-1}T_p^2,\qquad
    h_j=\left\lceil Qr_j/T_{[j]}\right\rceil .
$$
Starting with $F_j=0$ to the left of $J$, set
\begin{equation}\label{finishes}
    F_j=\max(F_{j-1},F_{j-W}+h_j),\qquad M=F_{\max J}.
\end{equation}

\begin{lemma}\label{split}
    Under \eqref{windowlocal},
    $$
        \left(\sum_{j\in J}\eta_j\right)^2\le K\frac{M}{Q}S.
    $$
    Moreover, for any finite decomposition $r_j=\sum_t v_{tj}$ with each row supported on a short set,
    $$
        \sum_t\left(\sum_{j\in J}v_{tj}^2\right)^{1/2}\ge\sqrt S .
    $$
\end{lemma}
\begin{proof}
    For $1\le t\le M$ use the coefficients
    $$
        \lambda_{tj}=\frac1{h_j}\one_{\{F_j-h_j<t\le F_j\}}.
    $$
    Since $h_j\le F_j\le M$, each $j$ occurs exactly $h_j$ times and $\sum_t\lambda_{tj}=1$.
    If $i\le j-W$, then $F_i\le F_{j-W}\le F_j-h_j$.
    Thus the support at any fixed $t$ is short.
    Cauchy--Schwarz in $t$ and \eqref{windowlocal} give
    $$
        \begin{aligned}
            \left(\sum_{j\in J}\eta_j\right)^2
            &\le M\sum_{t=1}^M\left(\sum_{j\in J}\lambda_{tj}\eta_j\right)^2\\
            &\le KM\sum_{j\in J}\frac{r_j^2}{h_j}
             \le\frac{KM}{Q}\sum_{j\in J}r_jT_{[j]}
             =\frac{KM}{Q}S .
        \end{aligned}
    $$
    For the second assertion sum each row of $(v_{tj})$ by residue class.
    Its Euclidean norm is unchanged since each class contains at most one nonzero entry.
    The resulting vectors sum to $(T_p)_p$, so the triangle inequality gives the claim.
\end{proof}

The calculation needs only the endpoints and column totals.
In each column we use the weighted form of \eqref{rankpair},
$$
    \sum_i u_i\left(u_i+2\sum_{j\prec i}u_j\right)=\left(\sum_i u_i\right)^2,
$$
valid in any strict total order by counting each off-diagonal pair at its later member.
Also $M$ is the largest sum of $h_j$ over a subsequence with successive gaps at least $W$.
Indeed the two alternatives in \eqref{finishes} omit or include the last index.
This gives a check by computing the maximum from the other end.

\subsection{The estimate at a new width}
For $2000\le b\le5797$ use
\begin{equation}\label{newwidth}
    d_b^*=\min\left(779,244+\left\lfloor\frac{17(b-2000)}{100}\right\rfloor\right),
    \qquad m=\lceil b\log_2 3\rceil+8 .
\end{equation}
The number of bits $m$ is fixed for the whole level.
Neither the ordering of the words nor the bound \eqref{signedmoment} depends on the width.
The width determines which terms can be centered and which Fourier scales apply.
Put $a=b-d_b^*$, $s_j=a+1-j$ and
$$
    J=\{j:|j-\lfloor m/2\rfloor|\le\lfloor\sqrt{11m}\rfloor,\quad s_j\ge35\}.
$$
The second restriction matters since the first alone allows $s_j=-23$.
The calculation checks that $J$ is nonempty and $6\le j\le a$ throughout $J$.

Fix any operator $\mathcal Q$ in \eqref{operator} at this width and one real test $|v|\le\one_{3\nmid y}$.
For $j\in J$ set
$$
    \eta_j=\frac Q2\av{v\,\mathcal Q D'_jP_j},\qquad
    E_s=10^9e_{\min(s,94)},\qquad
    r_j=1+\left\lfloor\sqrt{\ell_j'E_{s_j}^2}\right\rfloor ,
$$
using $\ell_j'$ from Section~\ref{reordercost} with $c=8$.

\begin{proposition}\label{windowprice}
    The estimate \eqref{windowlocal} holds with
    $$
        K=\frac{641\cdot4351\,Q}{2000\cdot1000\cdot10^{18}} .
    $$
    Consequently an upper numerator for $Q\calV_b$ at width $d_b^*$ is
    \begin{equation}\label{newcharge}
        z_b^*=\sum_{0\le j\le m,\ j\notin J}u'_j
          +1+\left\lfloor\sqrt{\left\lfloor
            \frac{641\cdot4351\,M S}{2000\cdot1000\cdot10^{18}}
          \right\rfloor}\right\rfloor .
    \end{equation}
\end{proposition}
\begin{proof}
    Take $\lambda_j$ as in \eqref{windowlocal}.
    In \eqref{weighted} use $\lambda_j(P_j-(500/641)p_j Z_j)$ in place of $P_j$ for each active count and put $\tau_j=e_{s_j}^2$.
    By Proposition~\ref{newmoment} the subtraction leaves the pairing unchanged and the first factor is bounded by
    $$
        \sum_{j\in J}\lambda_j^2 e_{s_j}^2\ell'_j/Q .
    $$
    For an increment of the weight at depth $h$, retain only active $j\ge h$.
    On each class modulo $3^h$ the shift in class coordinates is $3^{j-h}2^{-m}\beta'_{b-j}$.
    For a fixed character of order $3^{i-h}$ with $i>a$, the multiplier thus uses the same unit $2^{-m}\xi$ for every retained $j$.
    Characters of order at most $3^{a-h}$ give zero.
    The indices $i-j$ lie in a short set and $i-j\ge s_j\ge35$.
    Since the scales are nonincreasing, H26 gives
    $$
        \sum_j\frac{q_i^2|\varphi_{i-j}(2^{-m}\xi)|^2}{e_{s_j}^2}
        \le\sum_j\frac{|\varphi_{i-j}(2^{-m}\xi)|^2}{e_{i-j}^2}
        \le4.351 .
    $$
    Here the sums are over these retained counts, and gaps can be filled by nonnegative terms.
    Parseval and H29 as after \eqref{weighted} bound the second factor by $1.282\cdot4.351$.
    Including $Q^2/4$ from the definition of $\eta_j$ gives \eqref{windowlocal} since $r_j^2\ge10^{18}e_{s_j}^2\ell'_j$.

    Apply Lemma~\ref{split} before taking the supremum over $v$.
    For each omitted count use the positive submeasure of the law defining $W_b$ on the event $j_m=j$.
    Its mass is $p_j=2^{-m}\binom mj$ even if $j>b$, since we may continue exposing bits after the $b$th one.
    Each coefficient superlevel set gives a difference of two projections as in Section~\ref{moments}, so half its first norm costs at most $p_j$.
    This proves \eqref{newcharge}.
\end{proof}

For the chosen widths the largest $M$ is $73\,889\,206\,757\,464\,542$ at $b=4900$.
In particular $Q\le M\le1.026Q$ at all $3798$ levels.
Indeed the sum of the $h_j$ in any occupied column is at least $Q$, and its indices have successive gaps at least $W$.
Before rounding, our bound for the retained counts is $\sqrt{KMS/Q}$.
By the second part of Lemma~\ref{split}, it exceeds the infimum of the costs $\sqrt K\sum_t\|v_{t\cdot}\|_2$ by a factor of at most $\sqrt{M/Q}<1.013$.
This comparison concerns fixed $J$ and $r_j$ and gives no lower bound for the actual variation.

\subsection{Replacing the whole interval}
Both schedules have width $244$ on levels $1998$ to $2000$ and width $779$ on levels $5797$ to $5799$.
They use the same height $3^{k+6}$.
The advances from $2000$ through $5797$ and the intervening width changes therefore compare the same averages at the start of levels $2000$ and $5798$.
The change at $5799$ may use the row at $5798$, which is unchanged.
In particular the estimate from $5800$ on in Section~\ref{reprice} is unaffected.

The new widths satisfy $20\le d_k^*\le k/4$ and increase by zero or one at each step.
The limit in P13 is unchanged since the schedules eventually coincide.
The replacement errors in \cite[F.5, p.~60]{S} are uniform here.
There is at most one advance and one width change per level, with inverse depths at most $k$.
The bound $10^4\delta^{-2}\sum_{k\ge600}2^{-k}<2^{-100}$ still applies.
The separate unit reserved for the second branch of the comparison in Section~\ref{width} already covers all levels from $680$ on.

In units of $10^{-12}$ put
$$
    \begin{aligned}
        L&=693\,148\,000\,000, & A&=347\,259\,932\,186,\\
        B&=347\,945\,333\,253, & C&=101\,480\,562\,744 .
    \end{aligned}
$$
For each schedule write $Y_k$ for the numerator used with coefficient $L$ and $X_k$ for the numerator used in the other terms, both in units of $1/Q$.
Within the interval each schedule has $535$ increases, all with $d_{k-1}=d_k$ in that schedule.
Both estimates in Section~\ref{width} thus apply at every increase.
Define
\begin{equation}\label{blockcost}
    \begin{split}
        U_k(X)&=\min\{(2A-L)X_{k+1}+2CX_k,\,
                           (A+B-L)X_{k+1}+CX_{k-1}\},\\
        \mathcal B(d,Y,X)&=\sum_{k=2000}^{5797}\frac{LY_k}{Qd_k}
        +\sum_{\substack{2000\le k<5797\\ d_{k+1}=d_k+1}}
                  \frac{U_k(X)}{Qd_{k+1}} .
    \end{split}
\end{equation}
Subtracting $L$ in each alternative removes the part of the next advance included in the first sum.
For the original schedule put $X_k=x_k$ and $Y_k=z_k$ as in \eqref{packgain}.
Indeed that deduction changes only the first sum, leaving the excess and the transferred terms at their original prices.
For the new schedule use $X_k=Y_k=z_k^*$ from \eqref{newcharge}, which bounds all the required operators.
In both cases the second alternative in $U_k$ is chosen at every increase.

Here are the two sums in \eqref{blockcost}, truncated separately to six decimal places for display.
$$
    \begin{array}{lrr}
        &\text{First sum}&\text{Second sum}\\
        \mathcal B(d,z,x)&231\,588\,527.568053&5\,177\,612.162218\\
        \mathcal B(d^*,z^*,z^*)&208\,725\,416.752886&4\,712\,014.802028
    \end{array}
$$
Taking the difference of the exact rational sums gives
\begin{equation}\label{blockgain}
    G=\left\lfloor\mathcal B(d,z,x)-\mathcal B(d^*,z^*,z^*)\right\rfloor
      =23\,328\,708 .
\end{equation}
To see why the previous rounding is harmless, let $R$ be the sum of all unchanged upper estimates, including the allowances for errors.
The calculation of each intermediate cost $C'$ in Table~\ref{newbills} rounds costs up and deductions down.
In particular $R+\mathcal B(d,z,x)\le C'$ with the exact sums in \eqref{blockcost}.
The replacement gives $R+\mathcal B(d^*,z^*,z^*)\le C'-G$.
The decomposition is essential here, since an upper bound on the old total alone would give no such deduction.

Two separate calculations illustrate the roles of the order and width.
With the new widths and splitting, omitting the signed correction in \eqref{signedmoment} on this interval gives $7\,008\,336$ in place of $G$.
Keeping the correction and splitting but using the original widths gives $12\,789\,457$.
Both comparisons use \eqref{blockcost} against the same original schedule.

\section{Assembly and verification}\label{end}

\begin{table}[ht]
    \caption{Upper costs in units of $10^{-12}$, before (IV) and the refinements of Sections~\ref{packing} and~\ref{windows}.}\label{ledger}
    \centering\small
    \begin{tabular}{@{}llr@{}}
        \hline
        Contribution & Calculation & Cost\\
        \hline
        Advances $44$--$112$ & \eqref{newfirst} & $102\,185\,620\,199$\\
        Advances $113$--$179$ & $\rho(15\,263\,623\,645)$ & $15\,263\,605\,601$\\
        Changes at $113,180$ & F11 & $1\,209\,730\,984$\\
        Advances $180$--$678$ & $\rho(9\,492\,813\,840-1\,780\,922)$ & $9\,491\,021\,698$\\
        Changes $190$--$600$ & $321\,203\,293-4\,972\,821$ & $316\,230\,472$\\
        From $679$ & \eqref{baseend} & $1\,001\,072\,204$\\
        Advance errors & Section~\ref{other} & $1$\\
        Change errors & F.4 & $3$\\
        Signed means & \eqref{change} & $-12\,508\,668$\\
        \hline
        Total & & $129\,454\,772\,494$\\
        \hline
    \end{tabular}
\end{table}

\begin{table}[ht]
    \caption{Deduction \eqref{packgain}, intermediate cost $C'$ and final cost $C'-G$ in units of $10^{-12}$, with $G$ from \eqref{blockgain}.
    The first column lists inputs in addition to (I)--(III).}\label{newbills}
    \centering\small
    \setlength{\tabcolsep}{3pt}
    \begin{tabular}{@{}lrrrr@{}}
        \hline
        Extra input & \eqref{packgain} & $C'$ & $C'-G$ & $p(V)$ exceeds\\
        \hline
        None & $25\,523\,893$ & $129\,429\,248\,601$ & $129\,405\,919\,893$ & $0.100354639729$\\
        H28 & $28\,159\,051$ & $129\,426\,613\,443$ & $129\,403\,284\,735$ & $0.100372959661$\\
        (IV) & $32\,918\,198$ & $129\,334\,545\,498$ & $129\,311\,216\,790$ & $0.101013026975$\\
        (IV) and H28 & $35\,553\,356$ & $129\,331\,910\,340$ & $129\,308\,581\,632$ & $0.101031346907$\\
        \hline
    \end{tabular}
\end{table}

\begin{proof}[Proof of Theorem~\ref{conditional}]
    The telescoping comparison of input (I) bounds $10^{12}c_*\kappa\bar f$ by the sum of the costs in Table~\ref{ledger}.
    The first line uses Theorem~\ref{finite} and Proposition~\ref{upper}.
    For the other advances the outer factor $\log 2$ is replaced as in \eqref{newfirst}, keeping the original internal bounds.
    Both entries at $679$ are separately rounded terms in the source table and are removed before using \eqref{baseend}.
    The row of signed means is the combined deduction for both groups of changes.
    Since $H(x)\le 2x$ on $[0,1]$ by termwise comparison with $H(1)=1$, we have $c_*\ge1-2^{-27}$.
    Also $\kappa=\operatorname{arctanh}(1/7)$.
    Thus $\bar fD$ is at most the table total $C$, and $1-C/D>0.100015010631$.
    With (IV) subtract $87\,308\,798$ from the table total, obtaining $129\,367\,463\,696$.
    This gives $p(V)>0.100621991788$ before the changes of Section~\ref{packing}.
    At this stage the single-order variant of Theorem~\ref{finite} with (IV) gives a total of $129\,426\,979\,162$ and $p(V)>0.100208233184$.

    For each row of Table~\ref{newbills} take $J$ in \eqref{packgain} to contain the levels $680$ to $5799$.
    Include $5800$ to $13000$ exactly when using (IV) and $13001$ to $37399$ exactly when using H28 for these levels.
    Round down once after summing over $J$.
    In the first two rows deduct this amount from $129\,454\,772\,494$ and in the last two from $129\,367\,463\,696$.
    Thus the deduction of $87\,308\,798$ enters only once.
    This gives the intermediate costs $C'$.

    Apply the replacement in Section~\ref{windows} to each of the four comparisons.
    For example, in the last row the cost from $679$ becomes
    $$
        913\,763\,406-35\,553\,356-23\,328\,708=854\,881\,342 .
    $$
    Each rational lower bound $1-(C'-G)/D$ strictly exceeds the displayed decimal.
    In particular
    $$
        129\,313\,090\,603<0.899D<129\,313\,090\,604 ,
    $$
    so the last two costs are below the integer part of $0.899D$ by $1\,873\,813$ and $4\,508\,971$ units, respectively.
\end{proof}

\subsection{Reproducing the calculation}
The computational supplement contains the integer checks, the Lean files and a guide to the external inputs.
Start from the first version's \href{https://github.com/slawomir-borzdynski/collatz-compensation/tree/781ead062300efc178d02e5f06587e6d0910d50c}{revision \texttt{781ead062300}} of the repository
\begin{center}
    \small\url{https://github.com/slawomir-borzdynski/collatz-compensation}
\end{center}
In a fresh checkout verify \texttt{SHA256SUMS}.
Copy the contents of \texttt{anc/topics/} from this version into \texttt{topics/}, preserving the directory structure.
This updates the arithmetic and Lean drivers and adds the programs and proof for Section~\ref{windows}.
The program \texttt{e018\_total.py} with the option \texttt{--arithmetic-only} verifies the final costs and strict inequalities from the stated integer estimates.
The finite comparison needs no files from the external spectral search.
In particular, \texttt{e018\_inverse.cpp} constructs the inverse arrays and \texttt{e018\_savings.py} verifies the two allocations, six boundary estimates, three losses and the row-zero estimate.
The pair \texttt{e018\_windows.py}, \texttt{e018\_windows.cpp} reconstructs the prices used by that check.
The maximum number of retained unit residues is $2\cdot3^{16}=86\,093\,442$.
The calculations use integers, rational numbers and directed bounds.
No sampling is involved.

For the conditional application use the source archive of \cite{data}, version one.
The programs check the archive digest and the two files \texttt{rows.txt} and \texttt{kernels.json} produced by its limit calculation.
The certificate for the changed restrictions in Section~\ref{transfer} uses selected source routines.
The programs for the later terms check arithmetic using the original inputs.
For Section~\ref{packing}, \texttt{e019\_order.cpp} and \texttt{e019\_verify.cpp} compute the four vectors at length $725$ in two ways.
The program \texttt{e019\_tail.py} evaluates the $36\,720$ levels.
The program \texttt{e019\_check.py} verifies the input and output digests and recomputes the intermediate costs in Table~\ref{newbills}.
For Section~\ref{windows}, \texttt{e020\_order.py} recomputes the moments and the two sums in \eqref{blockcost}.
Starting from the same input vectors, \texttt{e020\_check.py} uses integer arithmetic of arbitrary precision, calculates $M$ in reverse order, checks the forward endpoints and assigns the cost of each change directly to the following advance.
It verifies the $3798$ rows, the two separate comparisons and all four final bounds.
After the commands for \texttt{e019\_check.py} in the repository guide, run
\begin{verbatim}
    w=.build/T006/E020
    python3 -B "$src/e020_order.py" "$v" "$original" "$w"
    python3 -B "$src/e020_check.py" "$v" "$original" "$w"
\end{verbatim}
The two programs use the same moment inputs and the same vector of corrections at length $725$.
These checks do not certify every external spectral or transport estimate.

\subsection{Scope of the Lean files}
The Lean 4 files use the definitions of \cite{Lean} and its density result, with a separate specialization for the initial weights.
The file \texttt{E017Budget.lean} identifies the principal F8 term, after replacements, with a sum over sites and proves the density implication from three propositions.
The proposition \texttt{Published} specifies original uniform bounds, \texttt{Savings} is the finite comparison for the avoidance indicator, and \texttt{Remaining} gives the bound for all other terms.
The name of the first proposition refers to the source estimates in a preprint.
Our $\cost(\paid-\raw)$ is exactly the right side of \texttt{Savings} since the signed weights in Lean include the factor $1000$ removed in \eqref{xi}.
The argument of \texttt{Savings} is $717\,422\,817$, to which the definition adds $423\,083\,630$.
The allowance in \texttt{Remaining} is $27\,181\,843\,497$, the sum of all but the first row in Table~\ref{ledger} after the deduction from (IV).
This is the intermediate result before Section~\ref{packing}.
The file \texttt{E018Dates.lean} proves the interval and shift inequalities and applies the allocation inequality to the actual clipped weights.

The file \texttt{E019Packing.lean} proves the finite pair identity, a bound from prescribed ranks, and the algebraic inequality for subtracting a multiple of the weight.
Its four density implications correspond to the intermediate costs $C'$ in Table~\ref{newbills}.
For the last one the allowance in \texttt{Remaining19} is $27\,181\,843\,497-35\,553\,356=27\,146\,290\,141$.

The file \texttt{E020Order.lean} proves the weighted pair identity and the two inequalities of Lemma~\ref{split} under the stated local bound and the conditions on lengths and endpoints.
The theorems \texttt{E020\_base}, \texttt{E020\_outer}, \texttt{E020\_middle} and \texttt{E020} give the final density implications in table order.
They assume \texttt{Published}, \texttt{Savings Joint.net} and \texttt{Block20} applied to the corresponding earlier allowance.
The last hypothesis requires a bound on the remaining terms reduced by $23\,328\,708$ units, hence $27\,122\,961\,433$ in the fourth row.
It is stronger than the earlier bound.
The option \texttt{--v2} of \texttt{e015\_lean.py} includes these proofs.
The theorem \texttt{E020\_target} gives $p(V)>0.101$ already with the third row's hypotheses, and \texttt{E020\_basin} uses the fourth row and verification below the threshold.
The enumeration and its identification with the sum, the moment and grid calculations, the application of H26 in Proposition~\ref{windowprice}, the numerical replacement \eqref{blockgain} and the external estimates remain outside the formal proof.

\end{document}